\documentclass[11pt]{article}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage[expansion=false]{microtype}
\AtBeginDocument{\setlength{\parfillskip}{0pt plus 0.8\textwidth}}
\usepackage{tikz}
\usetikzlibrary{automata, arrows.meta, decorations.pathreplacing}
\tikzset{
  mealy/.style={
    >={Stealth[round]}, shorten >=1pt, auto,
    every state/.style={draw, circle, minimum size=7mm, inner sep=1pt},
    every node/.style={font=\small},
  },
}

\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}{Corollary}

\newcommand{\F}{\mathbb{F}_2}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\ord}{ord}
\newcommand{\C}{\mathcal{C}}

\title{The automaton groups of the right-permutive\\ elementary cellular automata}
\author{Chris Salzberg\thanks{Shopify, 151 O'Connor Street, Ottawa, Ontario K2P 2L8, Canada.
  Email: \texttt{me@chrissalzberg.com}}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
  We determine the common closure in $\Aut(X^*)$ of the groups generated by eight invertible
  three-state automata over a binary alphabet. Four of the groups correspond to the minimised de
  Bruijn machines of right-permutive elementary cellular automata with non-affine local rules,
  among them the mirror of rule 30 (rule 86). The other four are compositions of these machines
  with the inverse lamplighter automaton. Each group contains explicit finitary elements that
  generate, topologically, a parallelotopic subgroup $P$ with
  indicatrix $\lceil 2^u/3\rceil$ at letter $u$; we call it the \emph{leapfrog subgroup}.
  In the common closure $P$ is normal, with quotient the
  2-adic integers: the $2^j$-th power of a step of any one of these cellular automata leaves
  $P$ exactly at level ${2^{j+1}+1}$, at the edge of its neighbourhood. This gives the order of the
  action on every level, and Hausdorff dimension $2/3$. The two remaining classes of invertible
  three-state machines on the same transition graph have closures inside $P$, of infinite index
  in the common closure. The four cellular automaton groups agree on every level of the tree,
  yet no two of them are isomorphic.
\end{abstract}



\section{Introduction}

The Mealy automaton is the simplest model of \emph{finite-state transduction},
the transformation of input to output through the transition of state. Every
computation is, in its essence, the iteration of such
transduction~\cite{sutner-iterating}. In this paper we study groups generated
by the states of invertible Mealy automata, known as \emph{automaton groups},
whose elements are tree automorphisms. Automaton groups have finite
descriptions but often exhibit exotic properties; the lamplighter group, for
example, was the first group found to have a discrete spectral
measure~\cite{grigorchuk-zuk}, providing the first counterexample
to the strong form of the Atiyah conjecture~\cite{glsz}.

As a two-state machine over a binary alphabet, the lamplighter exists in a
space of automata that generates only six distinct groups, all of them
well known~\cite{gns}. It is at three states that the picture changes:
the 5832 invertible three-state automata fall into 194 classes~\cite{bondarenko} generating
as many as 115 distinct groups~\cite[Thm.~III.1]{muntyan}, among them Aleshin's free group and the
Basilica group. Most of these groups remain little understood~\cite{bondarenko}.
Indeed, the majority are not contracting~\cite{bondarenko,davis}, placing them
beyond the reach of the main structural tools used in the field.

Here we show that ten classes of the three-state binary automata are bound
together by a single closure. The closure describes the invertible machines in
the three-state space that share the transition structure of a minimised de
Bruijn machine. Among these ten, eight form a family: four correspond to
non-affine right-permutive cellular automata, four others to compositions of
the first four with the inverse lamplighter automaton. The remaining two are
compositions of members of the family, their groups contained in the closure
without sharing it.
We prove that the eight groups of the family induce the same permutation group
on every level of the tree, and determine that group. The results are the
following:
\begin{itemize}
\item \textbf{Theorem~\ref{thm:A}} (\S\ref{sec:closure}). The groups of the family have a
  common closure. It is the closure of $P\langle F\rangle$, where $P$ is a
  parallelotopic subgroup~\cite{kaloujnine} with indicatrix
  $\lceil 2^u/3\rceil$ at letter $u$ (\S\ref{sec:core}) and $F$ is any state of the
  machine of a non-affine right-permutive rule; $P$ is normal in it. Its
  Hausdorff dimension is $2/3$, the same as that of $P$. We call $P$ the
  \emph{leapfrog subgroup}, since it is defined by a recursion that leaps
  over every other letter.
\item \textbf{Theorem~\ref{thm:B}} (\S\ref{sec:powers}). The $2^j$-th power of $F$ is in $P$ on the first
  $2^{j+1}$ levels and leaves it at level $2^{j+1}+1$. So the common closure has order
  $2^{\,s_n + \lceil\log_2 n\rceil - 1}$ on level $n \ge 2$, with
  $s_n = \sum_{u\le n}\lceil 2^u/3\rceil$, and it is $P \rtimes \mathbb{Z}_2$: its quotient by $P$
  is the 2-adic integers, and gives the net number of \emph{quadratic steps} in an element, the
  applications of the quadratic term $ab$ of the rule.
\end{itemize}
The four cellular automaton groups themselves are not isomorphic
(\S\ref{sec:distinct}), so the common closure is a statement about closures only. They are
distinguished through their elements of finite order, which in each case are those in $P$.
The groups of the remaining two
classes, \#840 and \#2402, have closures inside $P$, of infinite index in the common closure
(\S\ref{sec:other}). The closure of the Basilica group, the iterated monodromy group of $z^2-1$,
has the same order as $P$ on every level and the same Hausdorff dimension~\cite{pink}; $P$ is a form of it without
carries (\S\ref{sec:remarks}).

\section{The family}\label{sec:family}

\paragraph{The tree and its levels.}
Let $X = \{0,1\}$. The vertices of the rooted binary tree are the finite strings $X^*$, the root
is the empty string, and level $n$ is $X^n$. The infinite sequences $x = x_1x_2\ldots$ form the
boundary $X^\omega$ of the tree, each corresponding to the path through its prefixes. An \emph{automorphism} $g$ of the tree is a bijection
of $X^*$ preserving length and the prefix relation. The automorphisms form a group $\Aut(X^*)$, and we
compose right to left: for $x \in X^*$, $(gg')(x) = g(g'(x))$, so $g'$ acts first. An invertible
Mealy automaton over $X$ gives one automorphism per state, and the group it generates is a subgroup of
$\Aut(X^*)$~\cite{nekrashevych}.

Write $\Aut(X^n)$ for the automorphism group of the tree cut off at depth $n$, and
$\pi_n : \Aut(X^*) \to \Aut(X^n)$ for restriction: $\pi_n(g)$ is the permutation $g$ induces
on $X^n$. The topology on
$\Aut(X^*)$ makes two automorphisms close when they agree on a deep level, and the closure of a subgroup $G$ is
\[
  \overline{G} = \{\, g \in \Aut(X^*) : \pi_n(g) \in \pi_n(G) \text{ for every } n \,\}.
\]
Since $\pi_n(\overline G) = \pi_n(G)$, two groups have the same closure exactly when they have the same
action on every level.

\paragraph{Portraits.}
Every $g \in \Aut(X^*)$ can be written letter by letter as
\begin{equation}\label{eq:action}
  g(x)_i = x_i + \varphi^g_i(x_{<i}), \qquad \varphi^g_i : X^{i-1} \to \F ,
\end{equation}
where $x_{<i} = (x_1,\dots,x_{i-1})$, and similarly $x_{\le i} = (x_1,\dots,x_i)$. Here $\varphi^g_i(v)$ is the label at $v \in X^{i-1}$ of the portrait of
$g$~\cite[\S1.3.2]{nekrashevych}: whether $g$, having read $v$, swaps the next letter, i.e.\ whether
$v$ is an active vertex of $g$. (The sequence $(\varphi^g_i)$ is Kaloujnine's
\emph{tableau}~\cite{kaloujnine}.)

From $(gg')(x) = g(g'(x))$, we have
\begin{equation}\label{eq:product}
  \varphi^{gg'}_i(x) = \varphi^{g'}_i(x) + \varphi^g_i\big(g'(x)\big).
\end{equation}
The second term is evaluated at $g'(x)$: $g$ is applied to the output of $g'$.
Taking $g' = g^{-1}$, with the labels $\varphi_i$ of the identity all $0$ and $-1 = 1$ in $\F$, gives
the portrait of the inverse,
\begin{equation}\label{eq:inverse}
  \varphi^{g^{-1}}_i(x) = \varphi^g_i\big(g^{-1}(x)\big).
\end{equation}

\paragraph{Automorphisms active on one level.}
For $f : X^{k-1} \to \F$ let $\tau_k(f)$ be the automorphism with $\varphi_k =
f$ and $\varphi_i = 0$ for $i \ne k$: its active vertices are all on level
$k-1$, and it changes letter $k$ according to the first $k-1$ letters, with
the subscript indicating the level acted on. Elements on the \emph{same} level
commute, $\tau_k(f)\tau_k(f') = \tau_k(f+f')$, and form an elementary abelian
2-group $V_k = \{\tau_k(f)\} \cong \F^{X^{k-1}}$. Elements on different
levels in general do not commute: their commutator $[g,g'] = gg'g^{-1}g'^{-1}$
is computed in Lemma~\ref{lem:C}. Write $\sigma = \tau_1(1) \in V_1$ (change the
first letter; $1$ is the constant function on $X^0$) and $\kappa$ for the
complement (change every letter).

Every automorphism factors level by level, from the root down~\cite[Ch.~I]{kaloujnine}:
\begin{equation}\label{eq:peel}
  g = \tau_1(\varphi^g_1)\,\tau_2(\varphi^g_2)\,\tau_3(\varphi^g_3)\cdots
\end{equation}
The infinite product converges, since its truncation after $n$ factors agrees with $g$ on level
$n$. The factors act on different levels, so the order matters: the deepest acts first, so that
each factor depends only on letters that have not yet been changed. By~\eqref{eq:product},
$\tau_1(\varphi^g_1)^{-1}g$ has $\varphi_1 = 0$ and the same $\varphi_i$ as $g$ for $i \ge 2$,
so removing one factor at a time, from the root down, gives~\eqref{eq:peel}.
The automorphisms $\tau_k(f)$ are the building blocks we use in the sections that follow to define
subgroups, describe the effects of conjugation, and isolate parts of functions using commutators.

\paragraph{Right-permutive rules and their machines.}
A radius-1 rule $\rho(a,b,c)$ is \emph{right-permutive} if $c \mapsto \rho(a,b,c)$ is a bijection
for every $a,b$, i.e.\ $\rho(a,b,c) = c + \theta(a,b)$. There are sixteen. The eight with
$\theta$ non-affine are
\[
  \theta(a,b) = ab + \lambda_1 a + \lambda_2 b + \lambda_0, \qquad \lambda_i \in \F,
\]
and their de Bruijn machines minimise to three states and fall into four classes of the
classification of Bondarenko et al.~\cite{bondarenko}, whose classes consist of \emph{minimally
symmetric} automata: their minimisations differ only by inverting all states, renaming states, or
exchanging the two letters~\cite[Def.~9]{bondarenko}.

Table~\ref{tab:family}(a) lists the classes by their numbering.
\begin{table}[htb]
\centering
\begin{minipage}[t]{0.47\textwidth}
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Class & Rules & $\theta(a,b)$ \\ \midrule
\#875  & 106, 169 & $ab$;\ $ab+a+b+1$ \\
\#942  & 154, 166 & $ab+a$;\ $ab+b$ \\
\#2280 & 89, 101  & $ab+b+1$;\ $ab+a+1$ \\
\#2369 & 86, 149  & $ab+a+b$;\ $ab+1$ \\ \bottomrule
\end{tabular}\\[0.5em]
(a)
\end{minipage}\hfill
\begin{minipage}[t]{0.47\textwidth}
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Class & Partners & $\psi(d,e)$ \\ \midrule
\#960  & 86, 106  & $de$;\ $de+e$ \\
\#2284 & 149, 169 & $de+e+1$;\ $de+1$ \\
\#2371 & 154, 89  & $de+d+e$;\ $de+d+1$ \\
\#857  & 166, 101 & $de+d$;\ $de+d+e+1$ \\ \bottomrule
\end{tabular}\\[0.5em]
(b)
\end{minipage}
\caption{The classes of the family, numbered as in~\cite{bondarenko}. (a)~The classes of the eight non-affine right-permutive rules
$\rho(a,b,c) = c + \theta(a,b)$: the machine changes letter $u$ when $\theta(x_{u-2},x_{u-1}) = 1$. The
two rules in a row differ by exchanging the letters. (b)~The classes of their partners. At letter $u \ge 2$ the
partner's portrait label is $\theta(a,b) + b$, where $ab$ is a window of the running sums of the
input; $\psi(d,e) = \theta(d,d+e) + d + e$ is this label in the coordinates $d = a$ and
$e = a + b = x_{u-1}$ (Figure~\ref{fig:partner-step}(a)). The two partners in a row generate the same group.}
\label{tab:family}
\end{table}
The de Bruijn machine of $\rho$, read left to right, has four states $F_{st}$, $s,t \in X$, one for
each pair of letters $st$ at the left boundary of the row. The state of the machine is defined by the
last two letters it has read (Figure~\ref{fig:debruijn}), and on reading $x_i$ it writes
$\rho(x_{i-2},x_{i-1},x_i)$, so
\[
  F_{st}(x)_i = x_i + \theta(x_{i-2}, x_{i-1}), \qquad x_{-1} = s,\ x_0 = t .
\]
The output is the next row of the cellular automaton, displaced by one cell.
Since $\varphi^{F_{st}}_i = \theta(x_{i-2},x_{i-1})$, the label at each vertex
depends only on its last two letters, reflecting the locality of the rule. When
the window does not matter we drop
the subscript and write $F$.

\begin{figure}[tb]
\centering
\tikzset{run/.style={very thick, draw=black}, run2/.style={very thick, draw=black, dashed},
  dim/.style={draw=black!35}, start/.style={draw, very thick}}
\newcommand{\dbgraph}[1]{%
  \begin{tikzpicture}[mealy]
    \node[state] (00) at (0,0)   {$00$};
    \node[state] (01) at (1.8,1.2) {$01$};
    \node[state] (10) at (1.8,-1.2) {$10$};
    \node[state] (11) at (3.6,0) {$11$};
    #1
  \end{tikzpicture}}
\begin{minipage}[t]{0.365\textwidth}\centering
\dbgraph{%
  \path[->]
    (00) edge[loop left, dim] node[black!50] {$0$} ()
    (00) edge[bend left=15, dim] node[black!50] {$1$} (01)
    (01) edge[bend left=15, run] node {$0$} (10)
    (01) edge[bend left=15, dim] node[black!50] {$1$} (11)
    (10) edge[bend left=15, dim] node[black!50] {$0$} (00)
    (10) edge[bend left=15, dim] node[black!50] {$1$} (01)
    (11) edge[bend left=15, run2] node {$0$} (10)
    (11) edge[loop right, dim] node[black!50] {$1$} ();
  \node[state, fill=black!15] at (10) {$10$};
  \node[state, start] at (01) {$01$};
  \node[state, start] at (11) {$11$};}
\\[0.5em] (a)
\end{minipage}\hfill
\begin{minipage}[t]{0.365\textwidth}\centering
\dbgraph{%
  \path[->]
    (00) edge[loop left, dim] node[black!50] {$0$} ()
    (00) edge[bend left=15, run] node {$1$} (01)
    (01) edge[bend left=15, run] node {$0$} (10)
    (01) edge[bend left=15, run2] node {$1$} (11)
    (10) edge[bend left=15, dim] node[black!50] {$0$} (00)
    (10) edge[bend left=15, dim] node[black!50] {$1$} (01)
    (11) edge[bend left=15, run2] node {$0$} (10)
    (11) edge[loop right, dim] node[black!50] {$1$} ();
  \node[state, fill=black!15] at (10) {$10$};
  \node[state, start] at (00) {$00$};
  \node[state, start] at (01) {$01$};}
\\[0.5em] (b)
\end{minipage}\hfill
\begin{minipage}[t]{0.25\textwidth}\centering
  \begin{tikzpicture}[mealy]
    \node[state] (m0) at (-1.6, 0)   {$00$};
    \node[state] (m1) at ( 0.0, 1.2) {${\ast}1$};
    \node[state] (m2) at ( 0.0,-1.2) {$10$};
    \path[->]
      (m0) edge [loop left]    node {$0$} ()
      (m0) edge                node {$1$} (m1)
      (m1) edge [loop right]   node {$1$} ()
      (m1) edge [bend left=25] node {$0$} (m2)
      (m2) edge [bend left=25] node {$1$} (m1)
      (m2) edge                node {$0$} (m0);
  \end{tikzpicture}
\\[0.5em] (c)
\end{minipage}
\caption{The de Bruijn machine of a rule, before minimisation in~(a) and~(b) and after it in~(c).
States are defined by the last two letters the machine has read; reading $x$ leads from $st$ to $tx$,
along an edge labelled $x$. Start states are drawn thick, the shared end state shaded, and the two runs
solid and dashed. (a)~Started from $01$ and $11$, which differ only in the first letter of the window,
the machine reaches the same state after one letter, here $10$ on reading $0$. (b)~Started from $00$
and $01$, which differ in the second letter, it needs two letters: on reading $10$, the runs
$00 \to 01 \to 10$ (solid) and $01 \to 11 \to 10$ (dashed) meet at $10$. After two letters every
start window is forgotten: the machine is synchronizing at level~2 in the sense
of~\cite[\S3.3]{bleak}. (c)~When $\theta(0,1) = \theta(1,1)$, as for rule 86, minimisation merges
$01$ and $11$ into one state, ${\ast}1$; the edges labelled $1$ are those into ${\ast}1$.}
\label{fig:debruijn}
\end{figure}

Let $G_\theta = \langle F_{st} \rangle$. Minimisation only merges states that define the same
automorphism, so $G_\theta$ is also the group of the three-state machine classified
in~\cite{bondarenko} (see rule 86's machine in Figure~\ref{fig:composite}(a)). In
each row of Table~\ref{tab:family}(a) the two machines are \emph{symmetric} in the sense
of~\cite[Def.~8]{bondarenko}, differing by an exchange of the two letters, so their groups
$G_\theta$ are conjugate by the complement $\kappa$.

\paragraph{Lamplighter partners.}
The states $F_{0t}$ and $F_{1t}$ are equivalent exactly when
$\theta(0,t) = \theta(1,t)$, that is, for $t = \lambda_1$, so minimisation merges one pair of states and leaves three. With the edge labels
removed, the resulting graph is the same for all eight rules, up to exchanging the two letters:
three vertices, two of them with a loop (Figure~\ref{fig:debruijn}(c)).
The \emph{lamplighter partner} of $\rho$~\cite{salzberg}, or \emph{partner} for short, is a second
machine on the same graph. At each vertex whose window ends in~$1$, its two outgoing edges exchange
the letters they read and keep the letters they write; elsewhere it agrees with the machine
of~$\rho$ (Figure~\ref{fig:composite}(c)). It is again invertible with three states, but is not the
machine of any cellular automaton.

As its name suggests, the partner can also be built from the lamplighter automaton, and the proofs
use this second description. The lamplighter is the machine of
rule 102. Its two states $L_0$ and $L_1$ are named by their start letter $x_0$, and we write
$L(x)_i = x_i + x_{i-1}$: each adds to each letter the last letter it read. The inverse, in contrast,
adds the last letter it \emph{wrote}, thus taking running sums,
\[
  L^{-1}(x)_i = x_0 + x_1 + \dots + x_{i-1} + x_i = L^{-1}(x)_{i-1} + x_i,
\]
with $L^{-1}(x)_0 = x_0$. Applying $L^{-1}$ and then $F$, a step back
under rule 102 and then a step forward under $\rho$, is the mixed evolution studied
in~\cite{salzberg}, and the product of the two automata~\cite[\S1.3.5]{nekrashevych} realises it.
After one letter, every run of the product is in a strongly connected
component, formed by the states $\tilde F_{st} = F_{st}L_t^{-1}$ in which both factors record the same
last letter, and this component is the partner (Figure~\ref{fig:composite}). We write $\tilde G_\theta = \langle \tilde F_{st}\rangle$.

\begin{figure}[tb]
  \centering
  \vspace*{1.5em}
  \resizebox{\textwidth}{!}{%
  \begin{tikzpicture}[mealy, scale=1.33,
       every state/.append style={font=\large, minimum size=9mm, inner sep=0.5pt}]
    \begin{scope}[shift={(-4.95,1.62)}]
    \begin{scope}[scale=0.50, transform shape, every node/.append style={font=\Large},
                  every state/.append style={font=\Large, minimum size=8mm}]
      \node[state] (l0) at (-1.2, 0) {$0$};
      \node[state] (l1) at ( 1.2, 0) {$1$};
      \path[->]
        (l0) edge [loop left]    node {$0|0$} ()
        (l0) edge [bend left=20] node {$1|1$} (l1)
        (l1) edge [bend left=20] node {$1|0$} (l0)
        (l1) edge [loop right]   node {$0|1$} ();
    \end{scope}
    \end{scope}
    \begin{scope}[shift={(-4.24,-0.93)}]
    \begin{scope}[scale=0.50, transform shape, every node/.append style={font=\Large},
                  every state/.append style={font=\Large, minimum size=8mm}]
      \node[state] (i0) at (-2.4, 0)   {$00$};
      \node[state] (i1) at ( 0.0, 1.5) {${\ast}1$};
      \node[state] (i2) at ( 0.0,-1.5) {$10$};
      \path[->]
        (i0) edge [loop left]    node {$0|0$} ()
        (i0) edge                node {$1|1$} (i1)
        (i1) edge [loop above, very thick]   node {$1|0$} ()
        (i1) edge [bend left=25, very thick] node {$0|1$} (i2)
        (i2) edge [bend left=25] node {$1|0$} (i1)
        (i2) edge                node {$0|1$} (i0);
    \end{scope}
    \end{scope}
    \begin{scope}[scale=0.66, transform shape, every node/.append style={font=\large}]
      \node[state, fill=black!12] (D) at ( 0.0, 0) {${\ast}1_1$};
      \node[state, fill=black!12] (A) at (-2.5, 0) {$00_0$};
      \node[state, fill=black!12] (E) at ( 2.5, 0) {$10_0$};
      \node[state] (B) at (-2.5, 2.75) {$00_1$};
      \node[state] (C) at ( 2.5, 2.75) {${\ast}1_0$};
      \node[state] (F) at (-2.5,-3.00) {$10_1$};
      \path[->]
        (A) edge [loop left]    node {$0|0$} ()
        (A) edge                node {$1|1$} (D)
        (D) edge [loop above]   node {$0|0$} ()
        (D) edge [bend left=20] node {$1|1$} (E)
        (E) edge [bend left=20] node {$1|0$} (D)
        (E) edge [bend left=50] node {$0|1$} (A)
        (B) edge (A) (B) edge (D)
        (C) edge (E) (C) edge (D)
        (F) edge (A) (F) edge (D);
      \node at (-2.95, 2.03) {$1|0$};
      \node at (-1.42, 2.03) {$0|1$};
      \node at ( 2.95, 2.03) {$0|1$};
      \node at ( 1.42, 2.03) {$1|0$};
      \node at (-2.95,-2.28) {$1|1$};
      \node at (-1.42,-2.28) {$0|0$};
      \draw[dashed, black!55, rounded corners=3pt] (-4.55,-1.95) rectangle (3.55,1.72);
      \coordinate (aNE) at (3.55, 1.72);
      \coordinate (aSE) at (3.55,-1.95);
    \end{scope}
    \begin{scope}[shift={(5.62,-0.35)}]
    \begin{scope}[scale=0.62, transform shape, every node/.append style={font=\large}]
      \node[state, fill=black!12] (a) at (-2.4, 0)   {$00_0$};
      \node[state, fill=black!12] (d) at ( 0.0, 1.5) {${\ast}1_1$};
      \node[state, fill=black!12] (e) at ( 0.0,-1.5) {$10_0$};
      \path[->]
        (a) edge [loop left]    node {$0|0$} ()
        (a) edge                node {$1|1$} (d)
        (d) edge [loop above, very thick]   node {$0|0$} ()
        (d) edge [bend left=25, very thick] node {$1|1$} (e)
        (e) edge [bend left=25] node {$1|0$} (d)
        (e) edge                node {$0|1$} (a);
      \draw[dashed, black!55, rounded corners=3pt] (-4.5,-2.5) rectangle (1.7,3.35);
      \coordinate (bNW) at (-4.5, 3.35);
      \coordinate (bSW) at (-4.5,-2.5);
    \end{scope}
    \end{scope}
    \draw[dashed, black!55] (aNE) -- (bNW);
    \draw[dashed, black!55] (aSE) -- (bSW);
    \node at (-4.95,-2.70) {(a)};
    \node at (-0.33,-2.70) {(b)};
    \node at ( 4.75,-2.70) {(c)};
  \end{tikzpicture}}
  \caption{The machine of rule 86 and its partner, built as a product; an edge $x|y$ reads $x$ and
  writes $y$. (a)~The minimised machines of the inverse lamplighter (top, states
  $0,1$, the running sum so far) and of rule 86 (bottom), whose states are
  named by their windows, ${\ast}1$ being $01$ and $11$ merged. (b)~Their product. Each state is
  named by a state of rule 86 with a state of the inverse lamplighter, which acts first, as
  subscript~\cite[\S1.3.5]{nekrashevych}. All six states are distinguishable, so the product does not
  minimise to three states, but every run enters the boxed strongly connected component after one
  letter. (c)~That component, the partner, class \#960 of~\cite{bondarenko}. It has the graph
  of (a) and differs from rule 86 only at ${\ast}1_1$: the outgoing
  edges (thick) exchange the letters they read and keep the letters they write.}
  \label{fig:composite}
\end{figure}

\begin{figure}[tb]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[cell/.style={draw, minimum width=1.25cm, minimum height=0.5cm, inner sep=1pt},
                    bit/.style={draw, minimum width=0.5cm, minimum height=0.5cm, inner sep=1pt},
                    every node/.style={font=\small}]
  \foreach \i/\l in {0/1, 1/\cdots, 2/u-2, 3/u-1, 4/u, 5/\cdots}
    \node[font=\footnotesize] at (1.42*\i, 1.75) {$\l$};
  \foreach \i in {0,1,2,5}
    \node[cell] (x\i) at (1.42*\i, 1.3) {};
  \node[cell, fill=black!12] (x3) at (4.26, 1.3) {$e$};
  \node[cell] (x4) at (5.68, 1.3) {$x_u$};
  \foreach \i/\l in {0/{}, 1/{}, 4/y_u, 5/{}}
    \node[cell] (y\i) at (1.42*\i, 0.65) {$\l$};
  \node[cell, fill=black!12] (y2) at (2.84, 0.65) {$d$};
  \node[cell] (y3) at (4.26, 0.65) {$y_{u-1}$};
  \foreach \i in {0,1,2,3,5}
    \node[cell] (z\i) at (1.42*\i, 0) {};
  \node[cell] (z4) at (5.68, 0) {$x_u + \psi$};
  \node[left=4pt] at (x0.west) {$x$};
  \node[left=4pt] at (y0.west) {$y = L^{-1}(x)$};
  \node[left=4pt] at (z0.west) {$F(y)$};
  \draw[-{Stealth[length=3pt, width=2.5pt]}] (x3.south) -- (y3.north);
  \draw[-{Stealth[length=3pt, width=2.5pt]}] (x4.south) -- (y4.north);
  \draw[-{Stealth[length=3pt, width=2.5pt]}] (y2.east) -- (y3.west);
  \draw[-{Stealth[length=3pt, width=2.5pt]}] (y3.east) -- (y4.west);
  \node at (2.84,-0.75) {(a)};
  \begin{scope}[shift={(9.0,0)}]
    \node[bit, fill=black] (bx1) at (0.00, 1.3) {};
    \node[bit] (bx2) at (0.75, 1.3) {};
    \node[bit, fill=black] (bx3) at (1.50, 1.3) {};
    \node[bit, fill=black] (bx4) at (2.25, 1.3) {};
    \node[bit] (bx5) at (3.00, 1.3) {};
    \node[bit] (bx6) at (3.75, 1.3) {};
    \node[bit, fill=black] (bx7) at (4.50, 1.3) {};
    \node[bit] (bx8) at (5.25, 1.3) {};
    \node[bit, draw=black!32, fill=black!55] (by1) at (0.00, 0.65) {};
    \node[bit, draw=black!32, fill=black!55] (by2) at (0.75, 0.65) {};
    \node[bit, draw=black!32, fill=black!13] (by3) at (1.50, 0.65) {};
    \node[bit, draw=black!32, fill=black!55] (by4) at (2.25, 0.65) {};
    \node[bit, draw=black!32, fill=black!55] (by5) at (3.00, 0.65) {};
    \node[bit, draw=black!32, fill=black!55] (by6) at (3.75, 0.65) {};
    \node[bit, draw=black!32, fill=black!13] (by7) at (4.50, 0.65) {};
    \node[bit, draw=black!32, fill=black!13] (by8) at (5.25, 0.65) {};
    \node[bit, fill=black] (bz1) at (0.00, 0) {};
    \node[bit] (bz2) at (0.75, 0) {};
    \node[bit, fill=black] (bz3) at (1.50, 0) {};
    \node[bit] (bz4) at (2.25, 0) {};
    \node[bit] (bz5) at (3.00, 0) {};
    \node[bit] (bz6) at (3.75, 0) {};
    \node[bit, fill=black] (bz7) at (4.50, 0) {};
    \node[bit, fill=black] (bz8) at (5.25, 0) {};
    \foreach \c in {bx3, bx4, by2}
      \draw[thick, densely dotted] ([shift={(-1.2pt,-1.2pt)}]\c.south west) rectangle ([shift={(1.2pt,1.2pt)}]\c.north east);
    \draw[thick] ([shift={(-1.2pt,-1.2pt)}]bz4.south west) rectangle ([shift={(1.2pt,1.2pt)}]bz4.north east);
    \foreach \n in {1,...,8}
      \node[font=\footnotesize, above=1pt] at (bx\n.north) {\n};
    \node at (2.625,-0.75) {(b)};
  \end{scope}
\end{tikzpicture}}
\caption{The partner at letter $u \ge 2$. (a)~The inverse lamplighter turns $x$ into its running sums
  $y$, with $y_u = x_u + y_{u-1}$; the rule's step $F$ then reads
  $y_{u-2}$, $y_{u-1}$ and $y_u$. Since $y_{u-1} = x_{u-1} + y_{u-2}$ and $y_u
  = x_u + y_{u-1}$, the output depends only on $x_u$ and the shaded cells: it is
  $x_u + \psi(d,e)$, where $\psi$ depends on the shaded cells $d = y_{u-2}$ and $e = x_{u-1}$. Columns are indexed by $u$ along the top. (b)~The partner of
  rule 86, for which $\psi(d,e) = de$, started from the window $00$ on $x = 10110010$, with $1$s
  black; the middle row, written by the inverse lamplighter, is in two greys. At $u = 4$ the cells $d$, $e$ and $x_u$ of (a) are framed dotted and the output letter solid; here
  $y_2 = x_3 = 1$, so letter $4$ is changed.}
\label{fig:partner-step}
\end{figure}

The eight partners fall into four further classes of~\cite{bondarenko}, two rules each. The pairing
is different from the pairing of rules: 86 and 149 share a class, but their partners do not. We list
each partner by its portrait. Write $y = L^{-1}(x)$ for the row of running
sums, with $y_u = x_u + y_{u-1}$. At letter $u \ge 2$, the factor $F$
reads the window $y_{u-2}y_{u-1}$ of this row, so the partner writes (Figure~\ref{fig:partner-step})
\[
  F(y)_u = y_u + \theta(y_{u-2}, y_{u-1}) = x_u + y_{u-1} + \theta(y_{u-2}, y_{u-1}).
\]
Comparing with~\eqref{eq:action}, the partner's portrait label at letter $u$ is the output above
with the term $x_u$ removed,
\[
  \varphi_u = y_{u-1} + \theta(y_{u-2}, y_{u-1}).
\]
Write $d = y_{u-2}$ for the first letter of the window and $e = y_{u-2} + y_{u-1} = x_{u-1}$ for the
change between the two. Then $\varphi_u = \psi(d,e)$, where
\[
  \psi(d,e) = \theta(d, d+e) + d + e,
\]
which is $\theta(a,b) + b$ written in the coordinates $d = a$ and $e = a + b$.
Table~\ref{tab:family}(b) gives $\psi$ for the two partners in each class, each row
pairing a rule $\rho$ with the rule $\rho(a+1,b+1,c+1)$. Writing $s' = s+1$ and $t' = t+1$,
the machine of the second rule has states $F_{s't'}\,\kappa$. Complementing a running sum is equivalent to changing
its start state, $\kappa L_t^{-1} = L_{t'}^{-1}$, so the partner of the second rule has states
\[
  F_{s't'}\,\kappa L_t^{-1} = F_{s't'}L_{t'}^{-1} = \tilde F_{s't'}.
\]
This is the partner of the first rule with its states renamed, and the two groups are equal. Up to
symmetry there are therefore eight groups, one for each class, and we call them the \emph{family}.

\paragraph{Composites within the family.}

\begin{table}[tb]
\centering
\begin{tabular}{l|cc|cc}
          & \#960 & \#2284 & \#942  & \#2280 \\ \hline
\#2369    & $L$   & $L$    & \#840  & \#2402 \\
\#875     & $L$   & $L$    & \#2402 & \#840  \\ \hline
\#2371    & \#840 & \#2402 & $L$    & $L$    \\
\#857     & \#2402 & \#840 & $L$    & $L$
\end{tabular}
\caption{Composites of the classes of the family. Each cell is the class of every strongly
connected composite with at most three states of a member of its row with a member of its column,
in either order; $L$ is
the class of the lamplighter. For each row, column and cell, any two of the three classes have a
composite in the third.}
\label{tab:composites}
\end{table}

Consider the machines obtained by composing a member of one class of the family with a
member of another, from every pair of start states. Take a class to be closed under
the relabelling of states, exchange of letters, and inversion (so that inverses are
included). We keep the composites that are strongly connected once minimised and have at most
three states; the other strongly connected ones have four to eight. A finite check shows that each of these lands in the class given by its cell in Table~\ref{tab:composites}:
either the lamplighter class, or one of the classes \#840 and \#2402,
which reappear in~\S\ref{sec:other}. No composite of two classes on the same
side of the table, or of a class with itself, lands in any of the eleven
classes in the table.

Two features of the table follow from results proved below. The lamplighter cells come from
the definition of the partner: rearranging $\tilde F = FL^{-1}$ gives
$L = \tilde F^{-1}F$, so composing a rule's machine with its partner gives the
lamplighter. Meanwhile, the composites fall into cosets of the subgroup $P$ of \S\ref{sec:core}, the states of
the family all belonging to a single coset $PF$ (Lemma~\ref{lem:G}). So a composite with exactly
one factor inverted, such as the lamplighter, has its states $g'g^{-1}$ in $P$, and one with neither
or both inverted has its states in $PF^{\pm 2}$. Since the family's own states are
in $PF^{\pm 1}$, and these cosets are distinct (Corollary~\ref{cor:quotient}), no composite of two
of its classes is again in the family.

\section{The leapfrog subgroup}\label{sec:core}

This section defines a subgroup $P$ of $\Aut(X^*)$ by restricting, at each letter $u$, the function
$\varphi_u$ of an automorphism to a subspace $\C_u$. We define $\C_u$ by a recursion and then identify
it with a bound on Kaloujnine's height of a polynomial, which is how $P$ appears in the literature.
The proofs use both descriptions.

\paragraph{The leapfrog subspaces.}
A function $f : X^{u-1} \to \F$ is a unique reduced polynomial in $x_1,\dots,x_{u-1}$. For $u \ge 2$
it can therefore be written uniquely as
\begin{equation}\label{eq:split}
  f = s(x_1,\dots,x_{u-2}) + x_{u-1}\,r(x_1,\dots,x_{u-2}),
\end{equation}
where $r(z) = f(z0) + f(z1)$ for $z \in X^{u-2}$ is the Boolean derivative of $f$ in its last
letter (Akers' \emph{Boolean difference}~\cite{akers}), recording whether $f$ changes when letter $u-1$ does.

We will see in \S\ref{sec:finitary} that one step of the
cellular automaton makes each letter depend on the letter before it, and that conjugating by the step
moves such a dependence two letters further down. Accordingly, let $\C_1$ and $\C_2$ contain every
function, and for $u \ge 3$ let
\begin{equation}\label{eq:C}
  f = s + x_{u-1}\,r \in \C_u \iff r \text{ does not contain } x_{u-2} \text{ and } r \in \C_{u-2}.
\end{equation}
In words: letter $u$ may depend freely on the letters before $u-1$ ($s$ is unconstrained), and its
dependence on letter $u-1$ (that is, $r$) must ignore letter $u-2$ and satisfy the same condition two
letters earlier.  Since the conditions in~\eqref{eq:C} are linear, each $\C_u$ is a subspace, the
\emph{leapfrog subspace} at letter $u$: unrolling~\eqref{eq:C}, the dependence of letter $u$
passes back through letters $u-1, u-3, u-5, \dots$, leaping over the letters between them. Write $c_u$ for its dimension. The polynomials $s$
contribute $2^{u-2}$ dimensions and the admissible $r$
contribute $c_{u-2}$, so
\[
  c_u = 2^{u-2} + c_{u-2},
\]
with $c_1 = 1$, $c_2 = 2$. Unrolling the recursion down to $c_2$ or $c_1$ gives a geometric series
in powers of $4$:
\begin{align*}
  c_u &= 2^{u-2} + 2^{u-4} + \dots + 2^2 + 2 = \frac{2^u + 2}{3} \quad (u \text{ even}), \\
  c_u &= 2^{u-2} + 2^{u-4} + \dots + 2^1 + 1 = \frac{2^u + 1}{3} \quad (u \text{ odd}).
\end{align*}
Since $2^u \equiv 1$ or $2 \pmod 3$ according as $u$ is even or odd, both cases are
\[
  c_u = \lceil 2^u/3 \rceil \qquad (1, 2, 3, 6, 11, 22, 43, 86, \dots).
\]

The same alternate cells appear in Schoone and Daemen's study of the nonlinear map
$\chi$~\cite[Def.~12, Prop.~2]{schoone}, which is cellular automaton rule 210---the mirror image of rule 154,
identified earlier with the automaton of group \#942 in Table~\ref{tab:family}. In their formulation,
one step multiplies by $1+X$ the polynomial of the alternate cells behind a $1$ followed by
an even number of $0$s. This gives the order of their map on an odd ring of $n \ge 3$
cells, $2^{\lceil\log_2 n\rceil-1}$. In \S\ref{sec:powers}, we show that this is exactly the
order of the family on the first $n$ levels modulo the leapfrog subgroup
(Corollary~\ref{cor:orders}).

\paragraph{Heights.}
Following Kaloujnine~\cite[Ch.~II]{kaloujnine} (see also~\cite[\S5]{bier}), we define the
\emph{height} of a monomial $\prod_{t \in T} x_t$,~$T \subseteq \{1,\dots,u-1\}$ as
\begin{equation}\label{eq:height}
  h\Big(\prod_{t \in T} x_t\Big) = 1 + \sum_{t \in T} 2^{\,t-1} \le 2^{u-1},
\end{equation}
so that every height from $1$ to $2^{u-1}$ occurs exactly once among the monomials in
$x_1,\dots,x_{u-1}$.
The higher of two monomials is the one containing the last
variable in which they differ, the highest thus being $x_1x_2\cdots x_{u-1}$.
For monomials $m, m'$ in disjoint sets of variables, $h(mm') = h(m) + h(m') - 1$.
The height of a nonzero polynomial is the largest height of its monomials, and the height
of $0$ is $0$. The order for $u = 4$ is drawn in Figure~\ref{fig:heights}(a).

\begin{figure}[tb]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=1cm,y=0.32cm,font=\small]
  \draw[dashed] (-0.3,6) -- (7.85,6) node[right]{$c_4$};
  \draw[fill=white] (0.00,0) rectangle +(0.7,1);
  \node[below] at (0.35,0) {$1$};
  \node[below,yshift=-14pt] at (0.35,0) {$1$};
  \draw[fill=white] (1.00,0) rectangle +(0.7,1);
  \draw[fill=black!10] (1.00,1) rectangle +(0.7,1) node[pos=.5]{$x_{1}$};
  \node[below] at (1.35,0) {$x_1$};
  \node[below,yshift=-14pt] at (1.35,0) {$2$};
  \draw[fill=white] (2.00,0) rectangle +(0.7,1);
  \draw[fill=black!25] (2.00,1) rectangle +(0.7,2) node[pos=.5]{$x_{2}$};
  \node[below] at (2.35,0) {$x_2$};
  \node[below,yshift=-14pt] at (2.35,0) {$3$};
  \draw[fill=white] (3.00,0) rectangle +(0.7,1);
  \draw[fill=black!25] (3.00,1) rectangle +(0.7,2) node[pos=.5]{$x_{2}$};
  \draw[fill=black!10] (3.00,3) rectangle +(0.7,1) node[pos=.5]{$x_{1}$};
  \node[below] at (3.35,0) {$x_2x_1$};
  \node[below,yshift=-14pt] at (3.35,0) {$4$};
  \draw[fill=white] (4.00,0) rectangle +(0.7,1);
  \draw[fill=black!45] (4.00,1) rectangle +(0.7,4) node[pos=.5]{$x_{3}$};
  \node[below] at (4.35,0) {$x_3$};
  \node[below,yshift=-14pt] at (4.35,0) {$5$};
  \draw[fill=white] (5.00,0) rectangle +(0.7,1);
  \draw[fill=black!45] (5.00,1) rectangle +(0.7,4) node[pos=.5]{$x_{3}$};
  \draw[fill=black!10] (5.00,5) rectangle +(0.7,1) node[pos=.5]{$x_{1}$};
  \node[below] at (5.35,0) {$x_3x_1$};
  \node[below,yshift=-14pt] at (5.35,0) {$\mathbf{6}$};
  \draw[fill=white] (6.00,0) rectangle +(0.7,1);
  \draw[fill=black!45] (6.00,1) rectangle +(0.7,4) node[pos=.5]{$x_{3}$};
  \draw[fill=black!25] (6.00,5) rectangle +(0.7,2) node[pos=.5]{$x_{2}$};
  \node[below] at (6.35,0) {$x_3x_2$};
  \node[below,yshift=-14pt] at (6.35,0) {$7$};
  \draw[fill=white] (7.00,0) rectangle +(0.7,1);
  \draw[fill=black!45] (7.00,1) rectangle +(0.7,4) node[pos=.5]{$x_{3}$};
  \draw[fill=black!25] (7.00,5) rectangle +(0.7,2) node[pos=.5]{$x_{2}$};
  \draw[fill=black!10] (7.00,7) rectangle +(0.7,1) node[pos=.5]{$x_{1}$};
  \node[below] at (7.35,0) {$x_3x_2x_1$};
  \node[below,yshift=-14pt] at (7.35,0) {$8$};
  \draw[thick] (5.00,0) rectangle +(0.7,6);
  \node[above] at (5.35,6) {$B_4$};
  \node[below left] at (-0.3,0) {monomial};
  \node[below left,yshift=-14pt] at (-0.3,0) {height};
  \node[below,yshift=-32pt] at (3.85,0) {(a)};
  \begin{scope}[shift={(9.3,0)},y=0.16cm]
    \draw[fill=white] (0.00,0) rectangle +(0.7,1);
    \draw[fill=black!25] (0.00,1) rectangle +(0.7,2) node[pos=.5]{$x_{2}$};
    \node[below] at (0.35,0) {$x_2$};
    \node[below,yshift=-14pt] at (0.35,0) {$3$};
    \draw[fill=white] (1.00,0) rectangle +(0.7,1);
    \draw[fill=black!45] (1.00,1) rectangle +(0.7,4) node[pos=.5]{$x_{3}$};
    \draw[fill=black!10] (1.00,5) rectangle +(0.7,1);
    \draw (1.00,5.5) -- (0.82,3.5) node[left,font=\footnotesize,inner sep=1pt]{$x_1$};
    \node[below] at (1.35,0) {$x_3x_1$};
    \node[below,yshift=-14pt] at (1.35,0) {$6$};
    \draw[thick] (1.00,0) rectangle +(0.7,6);
    \node[above] at (1.35,6) {$B_4$};
    \draw[dashed] (-0.3,6) -- (1.85,6) node[right]{$c_4$};
    \draw[<->] (-0.15,3) -- (-0.15,6) node[midway,left,font=\scriptsize]{$3$};
    \draw[->,thick] (2.1,9) -- (2.9,9) node[midway,above]{$\times A$};
    \draw[fill=white] (3.40,0) rectangle +(0.7,1);
    \draw[fill=black!70] (3.40,1) rectangle +(0.7,16) node[pos=.5,text=white]{$x_5$};
    \draw[fill=black!25] (3.40,17) rectangle +(0.7,2) node[pos=.5]{$x_{2}$};
    \node[below] at (3.75,0) {$x_5x_2$};
    \node[below,yshift=-14pt] at (3.75,0) {$19$};
    \draw[fill=white] (4.60,0) rectangle +(0.7,1);
    \draw[fill=black!70] (4.60,1) rectangle +(0.7,16) node[pos=.5,text=white]{$x_5$};
    \draw[fill=black!45] (4.60,17) rectangle +(0.7,4) node[pos=.5]{$x_{3}$};
    \draw[fill=black!10] (4.60,21) rectangle +(0.7,1);
    \draw (4.60,21.5) -- (4.42,19.5) node[left,font=\footnotesize,inner sep=1pt]{$x_1$};
    \node[below] at (4.95,0) {$x_5x_3x_1$};
    \node[below,yshift=-14pt] at (4.95,0) {$22$};
    \draw[thick] (4.60,0) rectangle +(0.7,22);
    \node[above] at (4.95,22) {$B_6$};
    \draw[dashed] (3.1,22) -- (5.45,22) node[right]{$c_6$};
    \draw[<->] (3.25,19) -- (3.25,22) node[midway,left,font=\scriptsize]{$3$};
    \draw[decorate,decoration={brace,amplitude=4pt}] (5.38,17) -- (5.38,1) node[midway,right=5pt]{$A$};
  \end{scope}
  \node[below,yshift=-32pt] at (11.9,0) {(b)};
\end{tikzpicture}}
\caption{(a)~The eight monomials at letter $u = 4$, in order of height. Each monomial is drawn as a
base of height $1$ with a block of height $2^{t-1}$ stacked on it for each variable $x_t$, that
is $4$ for $x_3$, $2$ for $x_2$ and $1$ for $x_1$, so that the total is the height of the
monomial. Since the block for $x_3$ is taller than the blocks for $x_2$ and $x_1$ together, the
nearest letter decides the order. The outlined monomial is $B_4 = x_3x_1$, and the dashed line is
at its height $c_4 = 6$. The first four monomials, those without $x_3$, are below it; they span
the polynomials $s$ of~\eqref{eq:C}. (b)~Lemma~\ref{lem:facts}(b) for $u = 6$ and $l = 1$, so $A = x_5$, at half
the vertical scale. Left: $x_2$ and $B_4$, of heights $3$ and $c_4 = 6$. Right: both multiplied by
$A$. The block for $x_5$, of height $16$, goes in above the base of each, so both rise by $16$:
$x_5x_2$ has height $19$ and $B_6 = x_5x_3x_1$ has height $c_6 = 22$. The gap below the dashed line
stays $3$, so $x_5x_2$ is in $\C_6$ just as $x_2$ is in $\C_4$.}
\label{fig:heights}
\end{figure}

\begin{lemma}[bounding monomials]\label{lem:heights}
For every $u \ge 1$, $\C_u$ consists of the polynomials in $x_1,\dots,x_{u-1}$ of height at most
$c_u$. The monomial of height $c_u$ is $B_u = x_{u-1}B_{u-2} = x_{u-1}x_{u-3}x_{u-5}\cdots$, the product of every other
letter back from letter $u$, starting with the previous one. We call $B_u$ the \emph{bounding monomial}
of letter $u$.
\end{lemma}
\begin{proof}
Here $B_2 = x_1$ and $B_1 = 1$, the empty product. For $u \le 2$, $B_u$ is the highest monomial in
$x_1,\dots,x_{u-1}$, so by~\eqref{eq:height} every polynomial has height at most
$h(B_u) = 2^{u-1} = c_u$. Let $u \ge 3$~and~write
\[
  f = s_0 + s_1 x_{u-2} + x_{u-1}(r_0 + r_1 x_{u-2}), \qquad s_0, s_1, r_0, r_1 \text{ polynomials in } x_1,\dots,x_{u-3},
\]
so that $s = s_0 + s_1x_{u-2}$ and $r = r_0 + r_1x_{u-2}$ in~\eqref{eq:C}. Using $c_u = 2^{u-2} + c_{u-2}$:
\begin{itemize}
\item $s$ does not contain $x_{u-1}$, so it has height at most $2^{u-2}$ by~\eqref{eq:height};
\item for each monomial $m$ of $r_0$, $h(x_{u-1}m) = h(m) + h(x_{u-1}) - 1 = h(m) + 2^{u-2}$.
  So for nonzero $r_0$, $h(x_{u-1}r_0) = h(r_0) + 2^{u-2}$, and since $c_u = c_{u-2} + 2^{u-2}$,
  this is at most $c_u$ exactly when $h(r_0) \le c_{u-2}$;
\item each monomial of $x_{u-1}x_{u-2}r_1$ has height at least $2^{u-2} + 2^{u-3} + 1$, which is more
  than $c_u$, because $c_{u-2} \le 2^{u-3}$ by~\eqref{eq:height} ($\C_{u-2}$ is a space of functions
  on $X^{u-3}$).
\end{itemize}
Hence $h(f) \le c_u$ exactly when $r_1 = 0$ and $h(r_0) \le c_{u-2}$, which by induction
is~\eqref{eq:C}. Likewise $h(B_u) = h(x_{u-1}) + h(B_{u-2}) - 1 = 2^{u-2} + c_{u-2} = c_u$.
\end{proof}

So $c_u$ is the height of $B_u$, and a polynomial is in $\C_u$ exactly when none of its monomials
is higher than $B_u$, that is, when its leading monomial
(Kaloujnine's \emph{terme principal}~\cite[Ch.~II]{kaloujnine}) is at most $B_u$. The next lemma
collects three facts about $\C_u$ that are used repeatedly.

\begin{lemma}[membership]\label{lem:facts}\leavevmode
\begin{itemize}
\item[(a)] For $u \ge 2$, every polynomial in $x_1,\dots,x_{u-2}$ is in $\C_u$. For $u \ge 1$, so is
  every monomial~dividing~$B_u$.
\item[(b)] Let $l \ge 0$ and $u \ge 2l+1$, and let $A = x_{u-1}x_{u-3}\cdots x_{u-2l+1}$ be the first
  $l$ letters of $B_u$ ($A = 1$ if $l = 0$), so that
  \[
    B_u = \underbrace{x_{u-1}x_{u-3}\cdots x_{u-2l+1}}_{A}\;
          \underbrace{x_{u-2l-1}x_{u-2l-3}\cdots}_{B_{u-2l}} = A\,B_{u-2l} .
  \]
  Then for every polynomial $f$ in $x_1,\dots,x_{u-2l-1}$,
  \[
    A\,f \in \C_u \iff f \in \C_{u-2l}.
  \]
\item[(c)] With $l \ge 1$ and $A$ as in~(b), $A\,x_{u-2l} \notin \C_u$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) A polynomial in $x_1,\dots,x_{u-2}$ has height at most $2^{u-2} < c_u$ by~\eqref{eq:height},
and dropping variables from $B_u$ lowers the height. (b) For $l \ge 1$, $A\,f = x_{u-1}(A'f)$ with $A'$ the first $l-1$ letters of $B_{u-2}$, and $A'f$
does not contain $x_{u-2}$; so by~\eqref{eq:C}, $A\,f \in \C_u$ exactly when $A'f \in \C_{u-2}$, and
induction on $l$ gives the claim. (c) For $l = 1$ this is $x_{u-1}x_{u-2}$, which~\eqref{eq:C} excludes, and the induction of~(b)
reduces $l \ge 2$ to this case.
\end{proof}

\noindent Figure~\ref{fig:heights}(b) shows Lemma~\ref{lem:facts}(b) for $u = 6$, $l = 1$ in terms
of heights. The monomial in~(c) follows $B_u$ for $l$ letters and then takes the next letter, which
$B_u$ skips; for example, $x_3x_2$ is above $B_4 = x_3x_1$ in Figure~\ref{fig:heights}(a).

\begin{lemma}[invariance]\label{lem:I}
Let $g \in \Aut(X^*)$ and let $f$ be a polynomial in $x_1,\dots,x_{u-1}$. Then $h(f\circ g) = h(f)$.
More precisely, for every monomial $m = \prod_{t \in T} x_t$, composing with $g$ changes $m$ by
\[
  m\circ g - m = \sum_{t \in T} M_t\,p_t ,
\]
where $M_t = \prod_{s \in T,\, s > t} x_s$ and $p_t$ is a polynomial in $x_{<t}$. Furthermore, each
monomial of $M_t\,p_t$ is lower than $M_tx_t$, which divides $m$, so every monomial of
$m\circ g - m$ is lower than $m$.
\end{lemma}
\begin{proof}
By~\eqref{eq:action}, $m\circ g = \prod_{s \in T}\big(x_s + \varphi^g_s\big)$, with $\varphi^g_s$ a
polynomial in $x_{<s}$. Splitting off the factors one at a time from the highest letter down, by
$(x_t + \varphi^g_t)\,Q = x_t\,Q + \varphi^g_t\,Q$ with $Q$ the product of the factors below $x_t$,
gives
\[
  m\circ g = m + \sum_{t \in T} M_t\,p_t, \qquad
  p_t = \varphi^g_t\prod_{s \in T,\, s < t}\big(x_s + \varphi^g_s\big),
\]
and $p_t$ is a polynomial in $x_{<t}$. A monomial of $M_tp_t$ agrees with $M_tx_t$ above $x_t$ and
lacks $x_t$, so by~\eqref{eq:height} it is lower. Since $f\circ g - f$ is
the sum of the $m\circ g - m$ over the monomials $m$ of $f$, every monomial of $f\circ g - f$ is
lower than a monomial of $f$, and the highest monomial of $f$ is also the highest monomial of
$f\circ g$.
\end{proof}

\noindent This is Kaloujnine's Lemma~1 (\cite{kaloujnine}; \cite[Lemma~5.1]{bier}). Since $\C_u$
consists of the polynomials of height at most $c_u$ (Lemma~\ref{lem:heights}), $f\circ g \in \C_u$
for every $f \in \C_u$ and every $g \in \Aut(X^*)$.

\paragraph{The subgroup.}
Let
\[
  P = \{\, g \in \Aut(X^*) : \varphi^g_u \in \C_u \text{ for every } u \ge 1 \,\}.
\]
We call $P$ the \emph{leapfrog subgroup}.

\begin{lemma}\label{lem:P}
$P$ is a subgroup of $\Aut(X^*)$.
\end{lemma}
\begin{proof}
The identity, whose labels $\varphi_u$ are all $0$, is in $P$, since $0$ is in every subspace $\C_u$.
Let $g \in P$. By~\eqref{eq:inverse}, $\varphi^{g^{-1}}_u = \varphi^g_u \circ g^{-1}$, which is in
$\C_u$ by Lemma~\ref{lem:I}, so $g^{-1} \in P$. If also $g' \in P$, then by~\eqref{eq:product}
$\varphi^{gg'}_u = \varphi^{g'}_u + \varphi^g_u\circ g'$. The first term is in $\C_u$ since
$g' \in P$, and the second again by Lemma~\ref{lem:I}; since $\C_u$ is a subspace, their sum is too,
so $gg' \in P$.
\end{proof}

$P$ is also closed in the topology of \S\ref{sec:family}: it is defined by a separate condition on each
$\varphi^g_u$, and $\varphi^g_u$ is determined by $\pi_u(g)$, so an automorphism that agrees with
elements of $P$ on every level is in $P$. By~\eqref{eq:peel}, $P$ is topologically generated by the
$\tau_k(\C_k)$, $k \ge 1$. By Lemma~\ref{lem:heights}, $P$ is Kaloujnine's parallelotopic subgroup
with indicatrix $(c_1, c_2, \dots)$~\cite[Ch.~IV]{kaloujnine}, called an \emph{ideal subgroup}
in~\cite[\S6]{bier}.

On level $n$, $P$ consists of all sequences $(\varphi_1,\dots,\varphi_n)$ with $\varphi_u \in \C_u$,
so $|\pi_n(P)| = 2^{c_1 + \dots + c_n}$. By the closed forms above, $3c_u$ is
$2^u + 2$ for $u$ even and $2^u + 1$ for $u$ odd. Summing over $u \le n$, the powers of $2$ give
$2 + 4 + \dots + 2^n = 2^{n+1} - 2$, and since $\lfloor n/2\rfloor$ of the values of $u$ are even and
$\lceil n/2\rceil$ are odd, the added constants give
$2\lfloor n/2\rfloor + \lceil n/2\rceil = n + \lfloor n/2\rfloor$. Hence
\begin{equation}\label{eq:orderP}
  |\pi_n(P)| = 2^{\,s_n}, \qquad s_n = \sum_{u \le n} c_u = \tfrac13\big(2^{n+1} + n + \lfloor n/2\rfloor - 2\big).
\end{equation}

For $u \le 2$ every function is in $\C_u$, so $P$ contains $V_1$ and $V_2$, the automorphisms that
change only letter~$1$ or only letter~$2$ (\S\ref{sec:family}). By Lemma~\ref{lem:facts}(a), $P$ also contains the
complement $\kappa$ (all labels $1$) and the lamplighter states $L_0$ and $L_1$ of rule 102, introduced in
\S\ref{sec:family} ($\varphi_u = x_{u-1}$, a factor of $B_u$).

\section{Leapfrogging down the tree}\label{sec:finitary}

We now return to the family introduced in \S\ref{sec:family} and show that the closure
of each of its groups, the automorphisms matched by the group on every level,
contains the leapfrog subgroup $P$.
More precisely, for every $k$ and every $f \in \C_k$, the automorphism $\tau_k(f)$
is an element of $G_\theta$ and of $\tilde G_\theta$ (Proposition~\ref{prop:finitary}). The proof
is by induction on the level $k$: assuming $\tau_j(\C_j) \subseteq G$ for every $j < k$, where $G$
is $G_\theta$ or $\tilde G_\theta$, we obtain all of $\tau_k(\C_k)$ in three steps.
\begin{itemize}
\item[(a)] Conjugating an element of $\tau_{k-2}(\C_{k-2})$ by a state $F$ of the cellular automaton machine moves it
  down to level $k$, up to factors on levels $k-2$ and $k-1$ that are already in $G$ (Lemma~\ref{lem:F}). This
  gives, for each $r \in \C_{k-2}$, an element $\tau_k(w_r)$ of $G$ with
  $w_r = x_{k-1}r + s_r$, where $s_r$ is a polynomial in $x_1,\dots,x_{k-2}$. As in \S\ref{sec:core}, the
  change leapfrogs letter $k-1$ to land on letter $k$, and now depends on letter $k-1$ as well.

  For $G = \tilde G_\theta$, which need not contain $F$, and whose machine is not local, the same
  elements are obtained by conjugating by a partner state instead (end of the proof of
  Proposition~\ref{prop:finitary}).
\item[(b)] Commutators of level-$(k-1)$ elements with these elements fill $U_k$
  (Lemmas~\ref{lem:C} and~\ref{lem:S}).
\item[(c)] By~\eqref{eq:C}, every $\tau_k(f)$ with $f \in \C_k$ is one of the $\tau_k(w_r)$
  corrected by an element of $U_k$.
\end{itemize}
Here, for $k \ge 2$, $U_k \le V_k$ is the subgroup of the $\tau_k(f)$ with $f$ a polynomial in
$x_1,\dots,x_{k-2}$, that is, not depending on letter $k-1$; so $U_k \subseteq \tau_k(\C_k)$ by Lemma~\ref{lem:facts}(a).
We prove the three lemmas first.

\begin{figure}[b]
\centering
\begin{tikzpicture}[cell/.style={draw, minimum width=1.1cm, minimum height=0.7cm},
                    every node/.style={font=\small}]
  \foreach \i/\l in {0/y_1, 1/\cdots, 2/y_{j-1}, 3/y_j, 4/y_{j+1}, 5/y_{j+2}, 6/\cdots}
    \node[cell] (y\i) at (2.1*\i, 1.5) {$\l$};
  \node[cell, fill=black!25] at (y3) {$y_j$};
  \foreach \i/\l in {0/x_1, 1/\cdots, 2/x_{j-1}, 3/x_j, 4/x_{j+1}, 5/x_{j+2}, 6/\cdots}
    \node[cell] (x\i) at (2.1*\i, 0) {$\l$};
  \draw[decorate, decoration={brace, amplitude=5pt}]
    ([yshift=3pt]y0.north west) -- ([yshift=3pt]y2.north east)
    node[midway, above=6pt] {arguments of $f$};
  \node[above=3pt] at (y3.north) {changed if $f = 1$};
  \node[left=4pt] at (y0.west) {$y$};
  \node[left=4pt] at (x0.west) {$x$};
  \draw[-{Stealth}] ([xshift=-0.75cm]y0.south west) -- node[left] {$F$} ([xshift=-0.75cm]x0.north west);
  \foreach \k in {3,4,5}
    \draw[-{Stealth}, thick] (y3.south) -- (x\k.north);
  \node[below=2pt, align=center] at (x3.south) {always\\[2pt] \\[2pt] $\tau_j(f')$};
  \node[below=2pt, align=center] at (x4.south) {if $y_{j-1}$\\$= 1+\lambda_2$\\[2pt] $\tau_{j+1}(q)$};
  \node[below=2pt, align=center] at (x5.south) {if $y_{j+1}$\\$= 1+\lambda_1$\\[2pt] $\tau_{j+2}(w)$};
\end{tikzpicture}
\caption{Lemma~\ref{lem:F}. The conjugate $F\,\tau_j(f)\,F^{-1}$ steps back from $x$ to the row $y$
  before it, changes $y_j$ when $f(y_{<j}) = f'(x_{<j}) = 1$, and steps forward again. One step carries the change to
  at most three letters of $x$, since the label at each letter depends only on the two letters before it; each
  arrow is one factor of the lemma, with the condition under which that letter changes.}
\label{fig:conj}
\end{figure}

\begin{lemma}[conjugation by a step]\label{lem:F}
Let $F$ be a state of the machine of a non-affine right-permutive cellular
automaton $\rho$ from Table~\ref{tab:family}(a). For $f : X^{j-1} \to \F$, put $f' = f\circ F^{-1}$. Then
\[
  F\,\tau_j(f)\,F^{-1} = \tau_j(f')\,\tau_{j+1}(q)\,\tau_{j+2}(w) ,
\]
where $q$ is a polynomial in $x_1,\dots,x_{j-1}$, so $\tau_{j+1}(q) \in U_{j+1}$, and
$w = x_{j+1}\,f' + s$ with $s$ a polynomial in $x_1,\dots,x_j$. In particular, if $f \in \C_j$, then
$f' \in \C_j$ and $w \in \C_{j+2}$.
\end{lemma}
\begin{proof}
The conjugate takes $x$ to $y = F^{-1}(x)$, changes $y_j$ when $f(y_{<j}) = f'(x_{<j}) = 1$, and applies $F$ (Figure~\ref{fig:conj}).
By the definitions of $F$ and $\theta$ in \S\ref{sec:family}, with
$\theta(a,b) = ab + \lambda_1a + \lambda_2b + \lambda_0$, the outputs that contain $y_j$ are
\begin{align*}
  x_j     &= y_j + \theta(y_{j-2}, y_{j-1}), \\
  x_{j+1} &= y_{j+1} + \theta(y_{j-1}, y_j)
           = y_j\,(y_{j-1} + \lambda_2) + y_{j+1} + \lambda_1y_{j-1} + \lambda_0, \\
  x_{j+2} &= y_{j+2} + \theta(y_j, y_{j+1})
           = y_j\,(y_{j+1} + \lambda_1) + y_{j+2} + \lambda_2y_{j+1} + \lambda_0 .
\end{align*}
So changing $y_j$ flips $x_j$ always, $x_{j+1}$ when $y_{j-1} + \lambda_2 = 1$, and $x_{j+2}$ when
$y_{j+1} + \lambda_1 = 1$, and no later output, since later windows do not contain $y_j$. These are the changes made by
$\tau_j(f')$, $\tau_{j+1}(q)$ and $\tau_{j+2}(w)$, where
\[
  q(x_{\le j}) = (y_{j-1} + \lambda_2)\,f', \qquad w(x_{\le j+1}) = (y_{j+1} + \lambda_1)\,f'.
\]
Applied in the order $\tau_{j+2}(w)$,
$\tau_{j+1}(q)$, $\tau_j(f')$, each factor depends only on letters that have not yet been changed, so the
product is the conjugate.

For the claims about $q$ and $w$, $y_{j-1}$ depends only on $x_{<j}$, so $q$ is a polynomial in
$x_1,\dots,x_{j-1}$. Since $x_{j+1} = y_{j+1} + \theta(y_{j-1}, y_j)$, we have
$y_{j+1} + \lambda_1 = x_{j+1} + \theta(y_{j-1}, y_j) + \lambda_1$, so
\[
  w = x_{j+1}\,f' + \big(\theta(y_{j-1}, y_j) + \lambda_1\big)\,f',
\]
and the second term is a polynomial in $x_1,\dots,x_j$. If $f \in \C_j$, then $f' \in \C_j$ by
Lemma~\ref{lem:I}, and $w \in \C_{j+2}$ by~\eqref{eq:C}.
\end{proof}

\paragraph{Example.} For rule 86, $\theta(a,b) = ab + a + b$, so $\lambda_1 = \lambda_2 = 1$ and
$\lambda_0 = 0$. Take the state $F = F_{00}$, which computes
$x_i = y_i + y_{i-2}y_{i-1} + y_{i-2} + y_{i-1}$ with $y_{-1} = y_0 = 0$ (the start window, which
plays the role of a fixed left boundary of the cellular automaton), and take $j = 1$ and $f = 1$,
which changes letter~$1$ always; then $f' = 1$. Letter~$2$ changes when $y_0 + \lambda_2 = 1$, that is
always, so $q = 1$. Letter~$3$ changes when $y_2 + \lambda_1 = 1$, that is when $y_2 = 0$, and solving
$x_1 = y_1$, $x_2 = y_2 + y_1$ gives $w = y_2 + 1 = x_2 + x_1 + 1$. So
\[
  F_{00}\,\tau_1(1)\,F_{00}^{-1} = \tau_1(1)\,\tau_2(1)\,\tau_3(x_2 + x_1 + 1),
\]
and $w = x_2\,f' + s$ with $s = x_1 + 1$, as the lemma says: the change at letter~$1$ has
jumped over letter~$2$ to letter~$3$, picking up $x_2$.

\begin{lemma}[commutators]\label{lem:C}
For $\alpha$ a polynomial in $x_1,\dots,x_{k-2}$ and $f = s + x_{k-1}r$ as in~\eqref{eq:split},
\[
  [\tau_{k-1}(\alpha), \tau_k(f)] = \tau_k(\alpha r).
\]
\end{lemma}
\begin{proof}
Conjugating $\tau_k(f)$ by $\tau_{k-1}(\alpha)$ changes letter $k-1$ when $\alpha = 1$, applies
$\tau_k(f)$, and changes letter $k-1$ back, since $\alpha$ reads only the letters before $k-1$, which
neither of the other two steps changes. So the
conjugate is $\tau_k(g)$, where $g$ is $f$ with $x_{k-1}$ replaced by $x_{k-1} + \alpha$; since
$s$, $r$ and $\alpha$ do not contain $x_{k-1}$, $g = f + \alpha r$. The commutator is the conjugate
times $\tau_k(f)^{-1} = \tau_k(f)$, and elements on the same level multiply by adding their
functions, so
\[
  [\tau_{k-1}(\alpha), \tau_k(f)] = \tau_k(f + \alpha r)\,\tau_k(f) = \tau_k(f + \alpha r + f)
  = \tau_k(\alpha r).
\]
This is Kaloujnine's commutator
formula~\cite[Ch.~III, (3.2)]{kaloujnine} for two automorphisms active on adjacent levels.
\end{proof}

\begin{lemma}[span]\label{lem:S}
For $k \ge 3$, the products $\alpha\beta$ with $\alpha \in \C_{k-1}$ and $\beta \in \C_{k-2}$ span all
polynomials in $x_1,\dots,x_{k-2}$.
\end{lemma}
\begin{proof}
It suffices to obtain every monomial. The two bounding monomials interleave:
\[
  B_{k-1}B_{k-2} = (x_{k-2}x_{k-4}\cdots)(x_{k-3}x_{k-5}\cdots) = x_1x_2\cdots x_{k-2}.
\]
So a monomial
in $x_1,\dots,x_{k-2}$ splits into its letters among $x_{k-2}, x_{k-4}, \dots$, which form a monomial
dividing $B_{k-1}$, and the rest, which form one dividing $B_{k-2}$; these are in $\C_{k-1}$ and
$\C_{k-2}$ by Lemma~\ref{lem:facts}(a).
\end{proof}

\begin{proposition}[containment]\label{prop:finitary}
For every non-affine $\theta$, and for every $k \ge 1$ and $f \in \C_k$, $\tau_k(f) \in G_\theta$ and
$\tau_k(f) \in \tilde G_\theta$. These are elements of the groups themselves, not only of their closures. Hence
$P \subseteq \overline{G_\theta}$ and $P \subseteq \overline{\tilde G_\theta}$.
\end{proposition}
\begin{proof}
Let $G$ be $G_\theta$ or $\tilde G_\theta$. We show $\tau_k(\C_k) \subseteq G$ by induction on $k$. The
argument is the same for both groups except in the base cases and in step~(a), where it uses the
states of the machine of $\rho$; we give it for $G_\theta$ first, and then describe the changes for
$\tilde G_\theta$.

\textbf{$\boldsymbol{k = 1}$.} $\C_1$ consists of the constants, so $\tau_1(\C_1) = \{\tau_1(0), \tau_1(1)\} = \{1, \sigma\}$,
and it suffices to show $\sigma \in G$. Take $t = 1 + \lambda_1$. Started from $F_{0t}$ and $F_{1t}$, the machine is in the same
state after one letter (Figure~\ref{fig:debruijn}(a)), and the two differ in output 1 by $\theta(0,t) + \theta(1,t) = t + \lambda_1 = (1 + \lambda_1) + \lambda_1 = 1$. So
$F_{0t} = \sigma F_{1t}$, that is, $F_{0t}F_{1t}^{-1} = \sigma$.

\textbf{$\boldsymbol{k = 2}$.} $\C_2$ consists of all functions of $x_1$, so $\tau_2(\C_2) = V_2$, and we show
$V_2 \subseteq G$. $F_{00}$ and $F_{01}$ differ only in the second letter of their start window, and after two letters both
are in the same state (Figure~\ref{fig:debruijn}(b)), so $F_{00}F_{01}^{-1}$ acts only on letters 1 and 2. Write $y = F_{01}^{-1}(x)$,
so that $x_1 = y_1 + \theta(0,1)$ gives $y_1 = x_1 + \theta(0,1)$. The product changes letter 1 by
$\theta(0,0) + \theta(0,1) = \lambda_2$, which is the effect of $\sigma^{\lambda_2}$. It changes
letter 2 by $\theta(0,y_1) + \theta(1,y_1) = y_1 + \lambda_1 = x_1 + \theta(0,1) + \lambda_1$, which is
$1$ for exactly one value $v$ of $x_1$; this we can express as $\tau_2([x_1 = v])$, where
$[x_1 = v]$ is the indicator function of the vertex $v$ of level 1.
By the level-by-level factorisation~\eqref{eq:peel} for
$g = F_{00}F_{01}^{-1}$, whose labels $\varphi^g_u$ vanish for $u \ge 3$,
we have $g = \tau_1(\varphi^g_1)\,\tau_2(\varphi^g_2) = \sigma^{\lambda_2}\,\tau_2([x_1 = v])$,
and so $\sigma^{\lambda_2}g = \sigma^{\lambda_2}\sigma^{\lambda_2}\tau_2([x_1 = v]) = \tau_2([x_1 = v])$.

To obtain $\tau_2([x_1 = v + 1])$ for the other level-1 vertex, $v + 1$, we conjugate by $\sigma$:
applied to $x$, $\sigma\,\tau_2([x_1 = v])\,\sigma^{-1}$ first changes letter 1 to $x_1 + 1$, then changes
letter 2 exactly when $x_1 + 1 = v$, that is, when $x_1 = v + 1$. It then changes letter 1 back, thus
$\sigma\,\tau_2([x_1 = v])\,\sigma^{-1} = \tau_2([x_1 = v + 1])$.
Every function of $x_1$ is a sum of $[x_1 = 0]$ and $[x_1 = 1]$, so $\tau_2([x_1 = 0])$ and
$\tau_2([x_1 = 1])$ generate $V_2$. Both are in $G$, being products of states and $\sigma$.

\textbf{$\boldsymbol{k \ge 3}$}. Assuming $\tau_j(\C_j) \subseteq G$ for all $j < k$, we show
$\tau_k(\C_k) \subseteq G$, following the three steps outlined at the start of this section.
(a) For $r \in \C_{k-2}$, we leapfrog from level $k-2$ to level $k$ by applying Lemma~\ref{lem:F} with
$j = k-2$ to $\gamma = r\circ F$, which is in
$\C_{k-2}$ by Lemma~\ref{lem:I} and has $\gamma' = \gamma\circ F^{-1} = r$. This gives
$\tau_k(w_r) = \tau_{k-1}(q)^{-1}\tau_{k-2}(r)^{-1}\,F\tau_{k-2}(\gamma)F^{-1}$, where
$w_r = x_{k-1}r + s_r$, with $s_r$ a polynomial in $x_1,\dots,x_{k-2}$ determined by $r$.
Here $F$ is a state, and $\tau_{k-2}(\gamma)$, $\tau_{k-2}(r)$ and
$\tau_{k-1}(q) \in U_{k-1} \subseteq \tau_{k-1}(\C_{k-1})$ are in $G$ by
induction, so $\tau_k(w_r) \in G$.
(b) For $\alpha \in \C_{k-1}$, Lemma~\ref{lem:C} gives
$[\tau_{k-1}(\alpha), \tau_k(w_r)] = \tau_k(\alpha r) \in G$. By Lemma~\ref{lem:S} the products
$\alpha r$ span all polynomials in $x_1,\dots,x_{k-2}$, so these elements generate $U_k$, and
$U_k \subseteq G$.
(c) Let $f \in \C_k$. By~\eqref{eq:C}, $f = s_f + x_{k-1}r_f$ for some $r_f \in \C_{k-2}$ and some
polynomial $s_f$ in $x_1,\dots,x_{k-2}$. Taking $r = r_f$ in step~(a) gives
$w_r = x_{k-1}r + s_r$, whose $s_r$ is in general different from $s_f$. Since $x_{k-1}r = w_r + s_r$, we have
$f = s_f + s_r + w_r$, so $\tau_k(f) = \tau_k(s_f + s_r)\,\tau_k(w_r)$. The first factor is in
$U_k \subseteq G$ by~(b) and the second is in $G$ by~(a).

\textbf{The partners, $\boldsymbol{G = \tilde G_\theta}$.} The states $F$ of the machine of $\rho$
need not be in $\tilde G_\theta$, so in the base cases and in (a) we use the second description of
the partner states in \S\ref{sec:family} instead: $\tilde F = FL^{-1}$.
The base cases for $\tilde G_\theta$ reduce to those for $G_\theta$: for $k = 1$,
$\tilde F_{0t}\tilde F_{1t}^{-1} = F_{0t}L_t^{-1}L_tF_{1t}^{-1} = F_{0t}F_{1t}^{-1}$,
which as we showed is $\sigma$; for $k = 2$, the lamplighter states differ only in the first
letter they write, so $L_1 = \sigma L_0$, and thus
\[
  \tilde F_{00}\,\sigma\,\tilde F_{01}^{-1} = F_{00}L_0^{-1}\,\sigma\,L_1F_{01}^{-1}
  = F_{00}L_0^{-1}\,\sigma\,\sigma L_0F_{01}^{-1} = F_{00}F_{01}^{-1}.
\]
Since $\sigma \in \tilde G_\theta$, the case $k = 2$ then goes through as before.

In (a), with $j = k-2$, put $\tilde\gamma = \gamma\circ L^{-1}$, where $\gamma = r\circ F$.
Define $\tilde\gamma^+(x_{\le j}) = \tilde\gamma(x_{<j})$, so that
$\tau_j(\tilde\gamma)\tau_{j+1}(\tilde\gamma^+)$ changes letters $j$ and $j+1$ together. Since
$L^{-1}$ takes running sums, changing letters $j$ and $j+1$ of $L(x)$ and then applying $L^{-1}$
affects $x_j$ alone: later sums contain both changes, which cancel. So
$L^{-1}(\tau_j(\tilde\gamma)\tau_{j+1}(\tilde\gamma^+))L = \tau_j(\tilde\gamma\circ L) = \tau_j(\gamma)$,
and hence
\[
  \tilde F\,\big(\tau_j(\tilde\gamma)\tau_{j+1}(\tilde\gamma^+)\big)\,\tilde F^{-1}
  = F\,\big(L^{-1}\,\tau_j(\tilde\gamma)\tau_{j+1}(\tilde\gamma^+)\,L\big)\,F^{-1} = F\,\tau_j(\gamma)\,F^{-1},
\]
the conjugate used in (a). Here $\tilde\gamma \in \C_j$ by Lemma~\ref{lem:I}, and $\tilde\gamma^+$ is a
polynomial in $x_1,\dots,x_{j-1}$, so it is in $\C_{j+1}$ by Lemma~\ref{lem:facts}(a). By induction both factors are in
$G$, and so is $\tilde F$; hence $F\tau_j(\gamma)F^{-1} \in G$.

\textbf{The closure.} For either group $G$, each $g \in P$ is the limit of the finite products
$\tau_1(\varphi^g_1)\cdots\tau_n(\varphi^g_n)$ of~\eqref{eq:peel}, whose factors are in the
$\tau_n(\C_n) \subseteq G$; so $g \in \overline{G}$.
\end{proof}

\section{Theorem A: the common closure}\label{sec:closure}

From now on we fix one of the eight non-affine rules and a state $F$ of its machine. The results
below hold for every such choice, and by Lemma~\ref{lem:G} any two
choices differ by an element of $P$. For $u \le 2$ every function is in $\C_u$, so
$\varphi^F_u \in \C_u$. For $u \ge 3$,
\[
  \varphi^F_u = x_{u-2}x_{u-1} + \lambda_1 x_{u-2} + \lambda_2 x_{u-1} + \lambda_0 .
\]
Its coefficient of $x_{u-1}$ is $(x_{u-2} + \lambda_2)$, which contains $x_{u-2}$, so
$\varphi^F_u \notin \C_u$ by~\eqref{eq:C}, and $F \notin P$. Without the quadratic term $x_{u-2}x_{u-1}$,
however, the coefficient would be the constant $\lambda_2$; the remaining terms, meanwhile, are
all in $\C_u$. It is thus the quadratic term $ab$ of $\theta$ alone that takes $F$ out of $P$.

\begin{lemma}[$F$ normalises $P$]\label{lem:N}
$FPF^{-1} = P$.
\end{lemma}
\begin{proof}
Let $p \in P$. By~\eqref{eq:product} and~\eqref{eq:inverse},
\[
  \varphi^{FpF^{-1}}_u = \big(\varphi^p_u + \varphi^F_u\circ p - \varphi^F_u\big)\circ F^{-1}.
\]
Since $\varphi^p_u \in \C_u$, by Lemma~\ref{lem:I} it suffices that
$\varphi^F_u\circ p - \varphi^F_u \in \C_u$. For $u \le 2$ every function is in $\C_u$. For $u \ge 3$,
composing $\varphi^F_u$ with $p$ replaces each $x_t$ by $x_t + \varphi^p_t$, so
\[
  \varphi^F_u\circ p - \varphi^F_u
  = x_{u-1}\,\varphi^p_{u-2} + (x_{u-2} + \varphi^p_{u-2} + \lambda_2)\,\varphi^p_{u-1} + \lambda_1\varphi^p_{u-2}.
\]
The last two terms are polynomials in $x_1,\dots,x_{u-2}$, in $\C_u$ by Lemma~\ref{lem:facts}(a), and
$x_{u-1}\varphi^p_{u-2}$ is in $\C_u$ by~\eqref{eq:C}, since $\varphi^p_{u-2} \in \C_{u-2}$ does not
contain $x_{u-2}$. So $FPF^{-1} \subseteq P$. On each level,
conjugation by $\pi_n(F)$ maps the finite group $\pi_n(P)$ injectively into itself, hence onto
itself; so $F^{-1}PF \subseteq P$ as well, membership in $P$ being decided level by level.
\end{proof}

\begin{lemma}[the generators]\label{lem:G}
The states of the machines of the affine right-permutive rules, among them the lamplighter states
$L_0$ and $L_1$ of rule 102, are in $P$. Every state of the machine of a non-affine rule, and every partner state, is in the coset
$PF$, and hence outside $P$.
\end{lemma}
\begin{proof}
For $u \le 2$ every function is in $\C_u$, so it suffices to consider $u \ge 3$. For affine $\theta$,
every $\varphi_u = \theta(x_{u-2},x_{u-1})$ is $s + x_{u-1}r$ with $s$ a
polynomial in $x_1,\dots,x_{u-2}$ and $r$ a constant, so it is in $\C_u$ by~\eqref{eq:C}. For any
non-affine state $F'$, $\varphi^{F'F^{-1}}_u = (\varphi^{F'}_u + \varphi^F_u)\circ F^{-1}$, and the
quadratic terms $x_{u-2}x_{u-1}$ cancel, leaving affine terms; so $F'F^{-1} \in P$ by
Lemma~\ref{lem:I}. Finally, a partner state is $F'L^{-1} = (F'F^{-1})(FL^{-1}F^{-1})\,F$ for a
non-affine state $F'$ as above and a lamplighter state $L$; we showed $F'F^{-1}$ is in $P$,
and $FL^{-1}F^{-1}$ is in $P$ by Lemma~\ref{lem:N} since $L \in P$, so the
partner state $F'L^{-1} \in PF$. Since $F \notin P$, the coset $PF$ does not meet $P$.
\end{proof}

\begin{maintheorem}\label{thm:A}
Let $H$ be the group generated by the states of all sixteen right-permutive machines, and let
$G$ be any group of the family, that is, $G \in \{G_\theta, \tilde G_\theta\}$ for a non-affine
$\theta$. Then
\[
  \overline G = \overline H = \overline{P\langle F\rangle}.
\]
$P$ is a closed normal subgroup of $\overline H$, and on level $n$,
$\pi_n(\overline H) = \pi_n(P)\,\langle \pi_n(F)\rangle$, of order
$|\pi_n(P)|\cdot\ord_n = 2^{s_n}\cdot\ord_n$, where $\ord_n$, the least
$m \ge 1$ with $\pi_n(F)^m \in \pi_n(P)$, is a power of $2$.
\end{maintheorem}
\begin{proof}
By Lemma~\ref{lem:N}, $P\langle F\rangle = \{pF^m\}$ is a group in which $P$ is normal, and since conjugation is
continuous and $P$ is closed, $P$ is normal in $\overline{P\langle F\rangle}$ too. By Lemma~\ref{lem:G} every
generator of $H$ is in $P\langle F\rangle$, so $\overline H \subseteq \overline{P\langle F\rangle}$.
Conversely, $G$ is generated by the states of a non-affine machine or by partner states, each of
the form $pF$ with
$p \in P$, and $P \subseteq \overline G$ by Proposition~\ref{prop:finitary}; so $F \in \overline G$, and
$\overline{P\langle F\rangle} \subseteq \overline G \subseteq \overline H$ (here $G \subseteq H$,
since each partner state $F'L^{-1}$ is a product of states of right-permutive
machines). On level $n$ a set and
its closure have the same image, so $\pi_n(\overline H) = \pi_n(P)\langle\pi_n(F)\rangle$. Its quotient
by the normal subgroup $\pi_n(P)$ is cyclic, generated by the image of $\pi_n(F)$, so it has order
$\ord_n$, and $|\pi_n(\overline H)| = 2^{s_n}\cdot\ord_n$ by~\eqref{eq:orderP}.
Since $\pi_n(\overline H)$ is a subgroup of the 2-group $\Aut(X^n)$, $\ord_n$ is a~power~of~$2$.
\end{proof}

\noindent Since they are in $P$ (\S\ref{sec:core}), the complement $\kappa$ and the lamplighter states
$L_0$ and $L_1$ are in every closure $\overline G$.

\begin{corollary}[Hausdorff dimension]\label{cor:dim}
$\overline H$, and so every closure $\overline G$, has Hausdorff dimension $2/3$ in $\Aut(X^*)$,
the same as $P$.
\end{corollary}
\begin{proof}
For a closed subgroup $K$ of $\Aut(X^*)$ the Hausdorff dimension is
$\liminf_n \log|\pi_n(K)|/\allowbreak\log|\Aut(X^n)|$~\cite{barnea}, and $\log_2|\Aut(X^n)| = 2^n - 1$. By
Theorem~\ref{thm:A}, $\log_2|\pi_n(\overline H)| = s_n + \log_2\ord_n$. Every element of $\Aut(X^n)$
has order at most $2^n$, since its cycles on $X^n$ have lengths that are powers of $2$ and at most
$2^n$; so $0 \le \log_2\ord_n \le n$. By~\eqref{eq:orderP}, both $\overline H$ and $P$
therefore have $\log_2|\pi_n| = \tfrac23 2^n + O(n)$.
\end{proof}

\noindent For the next corollary, we recall two properties that a subgroup $G$ of $\Aut(X^*)$ may
have. The \emph{section} of $g \in G$ at a vertex $v$ is the automorphism $g'$ with
$g(vw) = g(v)g'(w)$ for every $w \in X^*$. The group $G$ is \emph{self-similar} if all sections of
its elements are again in $G$, as is the case for any group generated by the states of an automaton.
It is \emph{regular branch} over a normal subgroup $K$ of finite index if it is transitive on every
level and, for all $k_0, k_1 \in K$, the automorphism $xw \mapsto x\,k_x(w)$, which fixes the first
letter $x$ and applies $k_x$ to the rest, is also in $K$~\cite{sunic}.

\begin{corollary}[finite constraint]\label{cor:fc}
$\overline H$ is not finitely constrained, that is, not determined by its patterns of any bounded
size~\cite{sunic}, and no group of the family is regular branch.
\end{corollary}
\begin{proof}
$\overline H$ contains every $\tau_k(1)$, so it is transitive on every level. Suppose it were
finitely constrained. By Theorem~3 of~\cite{sunic}, a finitely constrained group that is
transitive on every level is the closure of a self-similar group that is regular branch over a
level stabiliser. By~\cite[Lemma~10, Prop.~6(b)]{sunic}, that group, and so its closure
$\overline H$, would have Hausdorff dimension $(r-t+1)/2^s$ for some integers $r$, $s$ and $t$, a
fraction whose denominator is a power of $2$. By Corollary~\ref{cor:dim}, however, the dimension
of $\overline H$ is $2/3$. Thus $\overline H$ cannot be finitely constrained.

Now suppose a group $G$ of the family were regular branch over $K$. Then $\overline H =
\overline G$ would be regular branch over $\overline K$, which has finite index and so contains a
level stabiliser. Since $\overline H$ is self-similar, as the closure of $G$, Theorem~3
of~\cite{sunic} would make it finitely constrained, which we have just proved cannot be true.
\end{proof}

\begin{corollary}[growth]\label{cor:growth}
Every group of the family has exponential growth.
\end{corollary}
\begin{proof}
Let $G$ be a group of the family. Its generators are in the coset $PF$ (Lemma~\ref{lem:G}), so
$G/(G \cap P)$ is cyclic, generated by the coset of any one of them. By a theorem of Rosset~\cite{rosset}, if $G$ did not have exponential
growth, then $G \cap P$ would be finitely generated, and so would have only finitely many
homomorphisms to $\F$. But it has infinitely many: for each $u$, taking $p$ to the coefficient of
$B_u$ in $\varphi^p_u$ is a homomorphism from $P$ to $\F$, by~\eqref{eq:product} and
Lemma~\ref{lem:I}, and no two of these agree on $G \cap P$, which contains every $\tau_u(B_u)$
(Proposition~\ref{prop:finitary}).
\end{proof}

\noindent For the groups $G_\theta$, this also follows from a theorem of
Olukoya~\cite[Thm.~1.1, Cor.~1.2]{olukoya}. The machine of a non-affine rule is synchronizing at
level~2 (Figure~\ref{fig:debruijn}), but its inverse is not synchronizing at any level: if it were, the
inverse of the step would again be a cellular automaton~\cite{bleak}, whereas no non-affine
right-permutive rule is injective on bi-infinite rows (each identifies two periodic rows of period at
most~$2$).

\section{Theorem B: the doubling}\label{sec:powers}

We have shown that the groups of the family share a common closure $\overline H$ in which $P$ is a
closed normal subgroup, and that on every level the quotient by $P$, generated by the image of $F$,
is cyclic. Yet $F$ is outside $P$, kept there by the quadratic term $ab$ of $\theta$; so too are
the partner states $\tilde F$ (Lemma~\ref{lem:G}). It remains to ask whether this keeps every power of these states out
of $P$, and if so how far out. We answer this for $F$ first, and then for every element of
$\overline H$.

The answer, given by Theorem~\ref{thm:B}, takes the form of a doubling: the powers of the step
$F$ are carried twice as far in twice as many steps, leaving $P$ only at the edge of
their neighbourhood (Figure~\ref{fig:leaving}). To prove this, we compute the powers of $F$ modulo $P$ one step at
a time (Proposition~\ref{prop:powers}); Theorem~\ref{thm:B} is the case of the powers $F^{2^j}$.

Consider the monomials
\[
  N_k(u) = \underbrace{x_{u-1}x_{u-3}\cdots x_{u-2k+1}}_{A_k(u)}\;x_{u-2k} = A_k(u)\,x_{u-2k},
  \qquad k \ge 1,\ u \ge 2k+1,
\]
with $A_k(u)$ the first $k$ letters of $B_u$, from Lemma~\ref{lem:facts}(b) with $l = k$.
The next letter of $B_u$ is $x_{u-2k-1}$, so $A_{k+1}(u) = A_k(u)\,x_{u-2k-1}$, and for
$u \ge 2k+3$, $N_{k+1}(u)$ can be written in terms of $A_k(u)$ as
\begin{equation}\label{eq:Nnext}
  N_{k+1}(u) = A_k(u)\,x_{u-2k-1}x_{u-2k-2} = A_k(u)\,N_1(u-2k),
\end{equation}
which is used in the proof below.
By Lemma~\ref{lem:facts}(c), the letter $x_{u-2k}$ pushes $N_k(u)$ above $B_u$,
so $N_k(u) \notin \C_u$. For $k = 1$, $N_1(u)$ is the quadratic term $x_{u-2}x_{u-1}$
keeping $F$ out of $P$ (\S\ref{sec:closure}); for larger $k$ the same applies to powers of $F$.

\begin{figure}[b]
\centering
\vspace*{6pt}
\input{fig-leaving.tex}
\vspace*{2pt}
\caption{The powers $F^t$ on levels $1$ to $17$: steps $0 \le t \le 128$ run across, levels down,
  level~$1$ at the top. A cell
  is black when $\varphi^{F^t}_u \notin \C_u$. Column $t$ leaves $P$ at level $2^{j+1}+1$, where
  $2^j$ is the highest power of $2$ dividing $t$; for the outlined columns $t = 2^j$ this is
  the doubling of Theorem~\ref{thm:B}. The columns $t$ divisible by $16$ leave below the grid, at the levels shown (not
  to scale). The figure is the same for every state $F$ of every non-affine machine.}
\label{fig:leaving}
\end{figure}

\begin{proposition}[integer powers]\label{prop:powers}
For every integer $t \ge 0$ and every $u \ge 1$,
\[
  \varphi^{F^t}_u \in \sum_{1 \le k \le (u-1)/2} \binom{t}{k}\, N_k(u) \;+\; \C_u ,
\]
with the binomial coefficients read modulo $2$.
\end{proposition}
\begin{proof}
Induction on $t$. For $t = 0$, $F^0$ is the identity, so $\varphi^{F^0}_u = 0$, which is in $\C_u$;
the sum on the right vanishes, since $\binom 0k = 0$ for $k \ge 1$.

For the step from $t$ to $t+1$, recall from \S\ref{sec:closure} that $\varphi^F_u \in \C_u$ for
$u \le 2$ and $\varphi^F_u \in N_1(u) + \C_u$ for $u \ge 3$.
By~\eqref{eq:product}, $\varphi^{F^{t+1}}_u = \varphi^F_u + \varphi^{F^t}_u\circ F$, and
the induction hypothesis gives $\varphi^{F^t}_u = \sum_k \binom tk N_k(u) + Q$ with $Q \in \C_u$.
Substituting,
\[
  \varphi^{F^{t+1}}_u = \varphi^F_u + \sum_k \binom tk\, N_k(u)\circ F + Q\circ F,
\]
where $Q\circ F \in \C_u$ by Lemma~\ref{lem:I}.

It remains to find each $N_k(u)\circ F$ modulo $\C_u$. Let $N = N_k(u) = A\,x_v$, with $A = A_k(u)$ and $v = u-2k$. By Lemma~\ref{lem:I}, $N\circ F - N = \sum_s M_sp_s$, the sum over the
letters $x_s$ of $N$, with $M_s$ the product of the letters of $N$ above $x_s$. For the lowest letter, $x_v$, $M_v = A$ and
$p_v = \varphi^F_v$. For a letter $x_s$ of $A$, the monomials of $M_sp_s$ are lower than $M_sx_s$ by
Lemma~\ref{lem:I}, and $M_sx_s$ divides $A$ and hence $B_u$, so they are lower than $B_u$ and in
$\C_u$ by Lemma~\ref{lem:heights}. So $N\circ F - N \in A\,\varphi^F_v + \C_u$. If $v \le 2$, then $\varphi^F_v \in \C_v$ and
$A\,\varphi^F_v \in \C_u$ by Lemma~\ref{lem:facts}(b). If $v \ge 3$, then, as above, $\varphi^F_v = N_1(v) + Q'$ with
$Q' \in \C_v$, so
$A\,\varphi^F_v = A\,N_1(v) + A\,Q' \in N_{k+1}(u) + \C_u$ by~\eqref{eq:Nnext} and
Lemma~\ref{lem:facts}(b).
So $N_k(u)\circ F \in N_k(u) + N_{k+1}(u) + \C_u$, where $N_{k+1}(u)$ is omitted when
$v \le 2$, that is, $u < 2k+3$.

For $u \le 2$ every function is in $\C_u$ and there are no $N_k(u)$, so let $u \ge 3$. Putting
$\varphi^F_u \in N_1(u) + \C_u$ and the $N_k(u)\circ F$ into the display above gives
\[
  \varphi^{F^{t+1}}_u \in N_1(u) + \sum_k \binom tk \big(N_k(u) + N_{k+1}(u)\big) + \C_u .
\]
Collecting terms, the coefficient of $N_k(u)$ is $\binom tk + \binom t{k-1} = \binom{t+1}k$, the
term $\binom t0 = 1$ being the $N_1(u)$ of $\varphi^F_u$.
\end{proof}

\begin{maintheorem}\label{thm:B}
Let $D_j = F^{2^j}$. For $u \le 2^{j+1}$, $\varphi^{D_j}_u \in \C_u$. For $u \ge 2^{j+1}+1$,
\[
  \varphi^{D_j}_u \in N_{2^j}(u) + \C_u .
\]
Hence $\pi_n(D_j) \in \pi_n(P)$ if and only if $n \le 2^{j+1}$.
\end{maintheorem}
\begin{proof}
Take $t = 2^j$ in Proposition~\ref{prop:powers}. For $0 < k < 2^j$ the binomial coefficient
$\binom{2^j}{k}$ is even by Lucas's theorem, and $\binom{2^j}{2^j} = 1$; the sum contains the term $k = 2^j$ exactly when
$2^j \le (u-1)/2$, that is, when $u \ge 2^{j+1}+1$. For such $u$, $\varphi^{D_j}_u \notin \C_u$,
since $N_{2^j}(u) \notin \C_u$.
\end{proof}

\begin{corollary}[orders]\label{cor:orders}
$\ord_1 = 1$ and $\ord_n = 2^{\lceil\log_2 n\rceil - 1}$ for $n \ge 2$. Hence, for
$n \ge 2$,
\[
  |\pi_n(\overline H)| = 2^{\,s_n + \lceil\log_2 n\rceil - 1}, \qquad
  s_n = \tfrac13\big(2^{n+1} + n + \lfloor n/2\rfloor - 2\big).
\]
For $n = 2,\dots,10$ these orders are $2^3, 2^7, 2^{13}, 2^{25}, 2^{47}, 2^{90}, 2^{176},
2^{348}, 2^{690}$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:A}, $\ord_n$ is the least $2^j$ with $\pi_n(D_j) \in \pi_n(P)$; by
Theorem~\ref{thm:B} that is the least $2^j$ with $2^{j+1} \ge n$. This holds exactly when
$j+1 \ge \lceil\log_2 n\rceil$, so for $n \ge 2$ the least $j$ is $\lceil\log_2 n\rceil - 1$. For
$n = 1$ the condition holds for every $j$, so $\ord_1 = 1$. The order of
$\pi_n(\overline H)$ then follows from Theorem~\ref{thm:A} and~\eqref{eq:orderP}.
\end{proof}

\begin{corollary}[the quotient]\label{cor:quotient}
$\overline H / P \cong \mathbb{Z}_2$, the group of 2-adic integers, topologically generated by the image of $F$.
\end{corollary}
\begin{proof}
Since $P$ is closed and normal, $\overline H/P$ is the inverse limit of the groups
$\pi_n(\overline H)/\pi_n(P)$. By Theorem~\ref{thm:A} these are cyclic, generated by the image of $F$, of
order $\ord_n$, which is a power of $2$ and, by Corollary~\ref{cor:orders}, unbounded.
Each is isomorphic to $\mathbb{Z}/\ord_n$, by the map taking the $m$-th power of the image
of $F$ to $m$. Restriction from level $n+1$ to level $n$ takes $\pi_{n+1}(F)$ to $\pi_n(F)$, so
under these isomorphisms it is reduction modulo $\ord_n$. The inverse limit is
thus $\mathbb{Z}_2$, and the image of $F$ in $\overline H/P$ goes to $1$, which generates
$\mathbb{Z}_2$ topologically since each element is a limit of integers.
\end{proof}

\noindent Call one application of the quadratic term $ab$ of $\theta$ a \emph{quadratic step}.
Identifying the image of $F$ with $1$, the quotient map $\chi : \overline H \to \mathbb{Z}_2$ gives
the net number of quadratic steps in an element; its kernel $P$ is then the set of elements for
which this number is $0$. By Lemma~\ref{lem:G}, $\chi$ is $1$ on every state of the non-affine
machines and their partners, and $0$ on the states of the affine machines.
On a product of states, it thus returns the number of non-affine and partner states, minus
the number of their inverses.

\begin{corollary}[the splitting]\label{cor:split}
Let $g \in PF$. Then $\overline{\langle g\rangle} \cong \mathbb{Z}_2$, $\overline{\langle g\rangle} \cap P = 1$, and
$\overline H = P \rtimes \overline{\langle g\rangle}$. So every element $x$ of $\overline H$ is uniquely $p\,g^{\chi(x)}$ with $p \in P$.
\end{corollary}
\begin{proof}
For $t \in \mathbb{Z}_2$, $g^t$ acts on level $n$ as $g^m$ for any integer $m \equiv t$ modulo
$|\langle\pi_n(g)\rangle|$, a power of $2$ since $\pi_n(\overline H)$ is a 2-group. This extends
$t \mapsto g^t$ continuously from $\mathbb{Z}$ to $\mathbb{Z}_2$, with image $\overline{\langle g\rangle}$. Composed with the quotient map
$\overline H \to \overline H/P \cong \mathbb{Z}_2$, which sends $g$ to the image of $F$, it is the
identity on $\mathbb{Z}$ and hence on $\mathbb{Z}_2$. So it is injective and $\overline{\langle g\rangle} \cap P = 1$.
Finally $P\,\overline{\langle g\rangle}$ is closed, being the product of two compact sets, and contains $P\langle g\rangle = P\langle F\rangle$,
whose closure is $\overline H$ by Theorem~\ref{thm:A}.
\end{proof}

\noindent The subgroups $\overline{\langle g\rangle}$ are not all conjugate in $\Aut(X^*)$. To see
this, note that $\pi_n(\overline{\langle g\rangle}) = \langle\pi_n(g)\rangle$, and take $g = F_{00}$:
on level~$2$ it changes letter~$1$ by $\theta(0,0)$ and letter~$2$ by $\theta(0,x_1)$, which are $0$
and $0$ for rule 154 but $0$ and $x_1$ for rule 86. So $\pi_2(\overline{\langle g\rangle})$ is
trivial for rule 154 and has order $2$ for rule 86, whereas conjugate subgroups of $\Aut(X^*)$ have
images of the same order on every level.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{\input{fig-digits.tex}}
\caption{Letters $6$ to $14$ of rule 86 on a random configuration, time
  running downward, with $u = 10$; letters $1$ to $5$ (not shown) are the same
  in every run. Left: the eight runs from the settings of the letters of
  $N_2(u) = A\,x_{u-4}$, $A = x_{u-1}x_{u-3}$ (marked by triangles),
  labelled by those settings. Right: their sum modulo $2$, letter by letter. Before
  letter $u$ the sum is $0$; at letter $u$ it is $\binom t2 \bmod 2$, the binary digit of $t$ at
  $2$, regardless of the surrounding configuration. After letter $u$ (grey) it depends on that
  surrounding configuration.}
\label{fig:digits}
\end{figure}

We now use the splitting (Corollary~\ref{cor:split}) to extend Proposition~\ref{prop:powers} from the
powers $F^t$ to every element $x$ of the common closure, with $t$ replaced by $\chi(x)$.

\begin{corollary}[2-adic powers]\label{cor:powers}
For every $x \in \overline H$ and every $u \ge 1$,
\[
  \varphi^x_u \in \sum_{1 \le k \le (u-1)/2} \binom{\chi(x)}{k}\, N_k(u) \;+\; \C_u ,
\]
with the binomial coefficients of the $2$-adic integer $\chi(x)$ read modulo $2$.
\end{corollary}
\begin{proof}
For $x = F^t$ with $t \ge 0$ this is Proposition~\ref{prop:powers}. Now let $x \in \overline H$. By Corollary~\ref{cor:split}, $x = p\,F^{\chi(x)}$ with $p \in P$, and
by~\eqref{eq:product} and Lemma~\ref{lem:I}, $\varphi^x_u \equiv \varphi^{F^{\chi(x)}}_u$ modulo
$\C_u$. The group $\pi_u(\Aut(X^*))$ has exponent $2^u$, so taking an integer $t \ge 0$ with
$t \equiv \chi(x)$ modulo $2^u$ gives $\pi_u(F^{\chi(x)}) = \pi_u(F^t)$; and since $k < 2^u$,
$\binom tk \equiv \binom{\chi(x)}k$ modulo $2$ by Lucas's theorem.
\end{proof}

By Lucas's theorem, $\binom{t}{2^i}$ is the binary digit of $t$ at $2^i$, so the monomials
$N_{2^i}(u)$ in $\varphi^x_u$ correspond, one each, to the binary digits of the number of
quadratic steps $\chi(x) \in \mathbb{Z}_2$ (Figure~\ref{fig:digits}). Modulo the leapfrog subspaces $\C_u$, the labels of $x$ thus encode this
number 2-adically. For nonzero $\chi(x)$, let $2^j$ be the highest power of $2$ dividing it;
then $\binom{\chi(x)}{k}$ is even for $0 < k < 2^j$ and odd for $k = 2^j$, so
$\varphi^x_u \in \C_u$ for $u \le 2^{j+1}$ and
$\varphi^x_{2^{j+1}+1} \notin \C_{2^{j+1}+1}$. So an element stays in $P$ on more levels the more
divisible by $2$ its number of quadratic steps is, as Figure~\ref{fig:leaving} shows for the powers
$F^t$; it stays in $P$ on every level exactly when it takes no net quadratic steps.
In particular, for $j = 0$, $\chi(x)$ is odd and thus never divisible by $2$, hence
$\varphi^x_3 \notin \C_3$ and $\varphi^x_3$ always contains $x_1x_2$, the only monomial outside
$\C_3$. Letter~$3$ is therefore enough on its own to derive the parity of the number of quadratic
steps.

More generally, every binary digit of $\chi(g)$ can be derived from the action of $g \in \overline H$ on
configurations. Sum $g(y)_u$ over all settings of a set $S$ of letters below $u$, a higher-order
derivative in the sense of Lai~\cite{lai}. The result is the coefficient of $\prod_{i\in S}x_i$
in $\varphi^g_u$, a polynomial in the other letters. Take $S$ the letters of $N_j(u)$; no monomial
of $\C_u$ is divisible by $N_j(u)$, which is higher than $B_u$ (Lemma~\ref{lem:facts}(c)), and for
$k \ne j$, $N_k(u)$ does not contain $x_{u-2j}$. So by Corollary~\ref{cor:powers} the sum is
$\binom{\chi(g)}{j}$ modulo $2$ on every configuration, the binary digit of $\chi(g)$ at $2^i$
when $j = 2^i$ (Figure~\ref{fig:digits} shows $j = 2$). At a letter $s < u$ it is $0$, since no
monomial of $y_s + \varphi^g_s$ contains $x_{u-1}$ together with another letter.

\section{The groups are distinct}\label{sec:distinct}

In this section we show that, while sharing the same closure,
the groups of the four cellular automaton classes are in fact distinct. The difference
can be found in their elements of finite order, which we show in Proposition~\ref{prop:torsion}
form a subgroup. Building on this, Proposition~\ref{prop:distinct-ca} separates these
classes by counting the orbits of this subgroup that are invariant under a step.

Write $P_{\mathrm{fin}}$ for the subgroup generated by the automorphisms $\tau_k(f)$, $f \in \C_k$.
By~\eqref{eq:peel} it consists of the \emph{finitary} elements of $P$, those that change only
finitely many letters, and $P$ is its closure. By Proposition~\ref{prop:finitary},
$P_{\mathrm{fin}} \subseteq G_\theta$ for every $\theta$, whereas $P$ itself is contained only in its
closure.

\begin{proposition}[elements of finite order]\label{prop:torsion}
Let $\theta$ be non-affine and $F$ a state of its machine. The elements of finite order of $G_\theta$
form the subgroup
\[
  T_\theta = G_\theta \cap P = \bigcup_{m \ge 0} F^{-m} P_{\mathrm{fin}} F^{m},
\]
which is locally finite, and $G_\theta = T_\theta \rtimes \langle F\rangle$. In particular
$G_\theta = \langle P_{\mathrm{fin}}, F\rangle$, and the commutator subgroup of $G_\theta$ is in $T_\theta$.
\end{proposition}
\begin{proof}
Take a configuration $x$, and let $y = F^{-1}(x)$, the configuration one step before $x$, so
$F(y) = x$. After two letters, the machine reading $y$ from $F$ reaches the same state as it
would from any other state $F'$ (Figure~\ref{fig:debruijn}). Therefore $F'(y)$ matches
$F(y) = x$ from letter~$3$ onwards. Hence $F'F^{-1}$, which takes $x$ to $F'(y)$,
changes only letters
$1$ and $2$, letter~$1$ by a constant and letter~$2$ by a function of $x_1$. These are in $\C_1$
and $\C_2$, respectively, so $F'F^{-1} \in P_{\mathrm{fin}}$. Thus every
state is in $P_{\mathrm{fin}}F$, and since $G_\theta$ is generated by its states and contains
$P_{\mathrm{fin}}$ by Proposition~\ref{prop:finitary},
$G_\theta = \langle P_{\mathrm{fin}}, F\rangle$.

By Lemma~\ref{lem:F}, for every $f \in \C_j$ the conjugate $F\tau_j(f)F^{-1}$ is a product of
generators of $P_{\mathrm{fin}}$, since $U_{j+1} \subseteq \tau_{j+1}(\C_{j+1})$, so
$FP_{\mathrm{fin}}F^{-1} \subseteq P_{\mathrm{fin}}$. Hence the
subgroups $F^{-m}P_{\mathrm{fin}}F^m$ increase with $m$, and their union $T_\theta$ is a subgroup of
$G_\theta$ with $FT_\theta F^{-1} \subseteq T_\theta$ and $F^{-1}T_\theta F \subseteq T_\theta$. So $F$
normalises $T_\theta$, and $G_\theta = T_\theta\langle F\rangle$, since the right side contains
$P_{\mathrm{fin}}$ and $F$, which generate $G_\theta$. A finitely generated subgroup of $P_{\mathrm{fin}}$ changes only the first
$n$ letters for some $n$, so it is finite; a finitely generated subgroup of $T_\theta$ is in one
$F^{-m}P_{\mathrm{fin}}F^m$, so it is finite too.

Since $G_\theta = T_\theta\langle F\rangle$, every element of $G_\theta$ is $tF^m$ with $t \in T_\theta$, and $T_\theta \subseteq P$ by
Lemma~\ref{lem:N}, so $\chi(tF^m) = m$. Hence $tF^m$ is in $P$ exactly when $m = 0$: so
$G_\theta \cap P = T_\theta$, $T_\theta \cap \langle F\rangle = 1$, and
$G_\theta = T_\theta \rtimes \langle F\rangle$. For $m \ne 0$, $\chi\big((tF^m)^k\big) = km \ne 0$ for
every $k \ne 0$, so $tF^m$ has infinite order. The commutator subgroup is in $T_\theta$ since
$G_\theta/T_\theta \cong \mathbb Z$ is abelian.
\end{proof}

\noindent Thus the group of a cellular automaton is generated by the finitary part of the leapfrog
subgroup and one step, and its elements of finite order are those that take no net quadratic steps.
In other words, $G_\theta$ is the ascending HNN extension of $P_{\mathrm{fin}}$ by the endomorphism
$p \mapsto FpF^{-1}$~\cite{lyndon-schupp}: the argument above applies verbatim to the extension,
and $\chi$ shows that its map onto $G_\theta$ is injective. In particular $G_\theta$ is elementary
amenable.

Next we compare the classes of Table~\ref{tab:family}. Exchanging the two letters of a machine conjugates its
group by $\kappa$, and the classes of~\cite{bondarenko} are closed under this exchange. So the
\emph{groups of a cellular automaton class} are the groups $G_\theta$ of the two rules in its
row, which are conjugate by $\kappa$ (\S\ref{sec:family}).

\begin{proposition}\label{prop:distinct-ca}
Groups of different cellular automaton classes (Table~\ref{tab:family}(a)) are not isomorphic; in
particular they are different subgroups of $\Aut(X^*)$.
\end{proposition}
\begin{proof}
For a group $G$ of a cellular automaton class, let $T$ be the subgroup of its elements of
finite order, and $N(G)$ the number of $T$-orbits in $X^\omega$ that are mapped to themselves by the
elements of $G$ with $\chi = 1$. By Proposition~\ref{prop:torsion} these elements form one coset $TF$,
so they all map a $T$-orbit to the same $T$-orbit.

We first show that $N$ is preserved by isomorphisms. This is not automatic, since $N$ depends on how
a group acts on $X^\omega$, and isomorphic groups can act differently. But Lavreniuk
and Nekrashevych~\cite[Thm.~2.10.1]{nekrashevych} show that, for weakly branch groups,
an isomorphism $\phi$ is induced by a homeomorphism $h$ of $X^\omega$, with
$\phi(g)(h(x)) = h(g(x))$. Thus the actions of the two groups differ only by the renaming $h$: if $g$ maps $x$ to
$y$, then $\phi(g)$ maps $h(x)$ to $h(y)$.

Applying this theorem requires that every group of a cellular automaton class be weakly
branch. Two conditions make this true: that each group acts transitively on every level, and
that for every vertex $v$ it has a nontrivial element that changes letters below $v$ only. The first
condition holds since $P_{\mathrm{fin}}$ contains every $\tau_k(1)$. For the second,
note that if $v$ has length $n$, its indicator function $f$ is a polynomial in
$x_1,\dots,x_n$, so it is in $\C_{n+2}$ by Lemma~\ref{lem:facts}(a). Hence the automorphism
$\tau_{n+2}(f)$, which is in $P_{\mathrm{fin}}$, is the element required for $v$:
it changes letter~$n+2$ of the sequences beginning with $v$ and nothing else.

So the theorem applies to an isomorphism $\phi$ between two groups of cellular automaton classes,
giving the homeomorphism $h$ above. And because $\phi$ maps the elements of finite order of one group onto those of the other, $h$
maps $T$-orbits to $T$-orbits. Moreover, since $\phi$ induces an isomorphism of the quotients
$\mathbb Z$, it maps the elements with $\chi = 1$ to those with $\chi = \pm 1$, which map the same
$T$-orbits to themselves. So $\phi$ preserves $N$.

Call two sequences \emph{equivalent} if they differ in finitely many letters. Every element of
$P_{\mathrm{fin}}$ changes only finitely many letters, so it maps each sequence to an equivalent one.
Conversely, each $\tau_k(1)$ changes letter $k$ and nothing else; if $y$ differs from $x$ in letters
$k_1, \dots, k_r$, the element $\tau_{k_1}(1)\cdots\tau_{k_r}(1)$ of $P_{\mathrm{fin}}$ therefore
maps $x$ to $y$. So the orbits of $P_{\mathrm{fin}}$ are the equivalence classes, and by
Proposition~\ref{prop:torsion} the $T_\theta$-orbit of $x$ is the union over
$m \ge 0$ of the images under $F^{-m}$ of the class of $F^mx$.

Since $F$ maps this orbit onto the orbit of $Fx$, it maps the orbit to itself exactly when the orbit
contains $Fx$, that is, when $F^{m+1}x$ is equivalent to $F^mx$ for some $m$. As $F$ changes letter
$i$ of a sequence $y$ exactly when $\theta(y_{i-2},y_{i-1}) = 1$, this happens exactly when, for some
$m$, the sequence $y = F^mx$ has $\theta(y_{i-2},y_{i-1}) = 0$ for all large $i$.

To count these orbits, note that a state $F$ depends only on the two previous letters, so it maps
equivalent sequences to equivalent ones. Hence if $y$ and $y'$ are two such sequences, $F^ky$ is
equivalent to $y$, and $F^ky'$ to $y'$, for every $k$. If they lie in the same orbit, then by
the description of the orbits above, $F^ky'$ is equivalent to $F^ky$ for some $k$, and hence $y'$ to
$y$. Therefore two such orbits are equal exactly when the corresponding sequences $y$
are equivalent, and $N(G_\theta)$ is the number of classes of sequences $y$ with
$\theta(y_{i-2},y_{i-1}) = 0$ for all large $i$:
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Class & Rules & $\theta(a,b) = 0$ for $ab$ in & $N(G_\theta)$ \\ \midrule
\#2369 & 86, 149  & $\{00\}$;\ $\{11\}$ & $1$ \\
\#942  & 154, 166 & all but $10$;\ all but $01$ & $2$ \\
\#2280 & 89, 101  & $\{01\}$;\ $\{10\}$ & $0$ \\
\#875  & 106, 169 & all but $11$;\ all but $00$ & uncountable \\ \bottomrule
\end{tabular}
\end{center}
For \#2369 the sequences are those ending in $0^\infty$ (rule 86), or in $1^\infty$ (rule 149); for
\#942, those ending in $0^\infty$ and those ending in $1^\infty$, since a sequence avoiding $10$ (or
$01$) is constant from some letter on; for \#2280 there are none, since two overlapping windows cannot both be $01$, nor both $10$;
for \#875 every sequence without two consecutive $1$s (or $0$s) qualifies. The four classes thus have
different values of $N$, so their groups are not isomorphic.
\end{proof}

\section{The other machines on the graph}\label{sec:other}

\begin{figure}[tb]
  \centering
  \begin{tikzpicture}[mealy, scale=1.1,
      bit/.style={draw, minimum width=0.4cm, minimum height=0.4cm, inner sep=0pt}]
    \foreach \dx/\name/\la/\lb/\lc/\ld/\le/\lf/\ys/\rn in {
        0/a/{$0|0$}/{$1|1$}/{$0|1$}/{$1|0$}/{$0|0$}/{$1|1$}/{1,1,0,1,0,0,1,1}/154,
        5.2/b/{$0|1$}/{$1|0$}/{$0|0$}/{$1|1$}/{$0|1$}/{$1|0$}/{0,0,1,0,1,1,0,0}/101} {
      \begin{scope}[shift={(\dx,0)}]
        \node[state] (\name0) at (-1.6, 0)   {$00$};
        \node[state] (\name1) at ( 0.0, 1.1) {${\ast}1$};
        \node[state] (\name2) at ( 0.0,-1.1) {$10$};
        \path[->]
          (\name0) edge [loop left]    node {\la} ()
          (\name0) edge                node {\lb} (\name1)
          (\name1) edge [loop above]   node {\lc} ()
          (\name1) edge [bend left=25] node {\ld} (\name2)
          (\name2) edge [bend left=25] node {\le} (\name1)
          (\name2) edge                node {\lf} (\name0);
        \foreach \v [count=\i] in {1,0,1,1,0,0,1,0} {
          \ifnum\v=1 \node[bit, fill=black] at (-2.6+0.4*\i, -2.3) {};
          \else \node[bit] at (-2.6+0.4*\i, -2.3) {}; \fi }
        \foreach \v [count=\i] in {1,1,0,0,0,0,1,1} {
          \ifnum\v=1 \node[bit, draw=black!32, fill=black!55] at (-2.6+0.4*\i, -2.75) {};
          \else \node[bit, draw=black!32, fill=black!13] at (-2.6+0.4*\i, -2.75) {}; \fi }
        \foreach \v [count=\i] in \ys {
          \ifnum\v=1 \node[bit, fill=black] at (-2.6+0.4*\i, -3.2) {};
          \else \node[bit] at (-2.6+0.4*\i, -3.2) {}; \fi }
        \node[anchor=east] at (-2.45, -2.3)  {$x$};
        \node[anchor=east] at (-2.45, -2.75) {$e$};
        \node[anchor=east] at (-2.45, -3.2)  {$y$};
        \draw[->] (1.15,-2.68) -- node[right, font=\footnotesize] {$86$} (1.15,-2.37);
        \draw[->] (1.15,-2.82) -- node[right, font=\footnotesize] {$\rn$} (1.15,-3.13);
        \node at (-0.8,-3.9) {(\name)};
      \end{scope}
    }
  \end{tikzpicture}
  \caption{Two other machines with the vertices and edges of Figure~\ref{fig:debruijn}(c), but
  different letters.
  (a)~Labelling with $\mu = ab+a+b$ and $\nu = b$, of class \#840. (b)~Labelling with
  $\mu = ab+a+b$ and $\nu = b+1$, of class \#2402. Below each machine is its run from $00$ on
  $x = 10110010$, with $1$s black. The middle row, in two greys, gives $e$ for each edge of the
  run: one step of rule 86 takes it to $x$, and one step of rule 154 in~(a), or of rule 101
  in~(b), takes it to $y$.}
  \label{fig:other}
\end{figure}

The machines of the family all have the same graph, up to exchanging the two letters, and differ
only in the letters on its edges (\S\ref{sec:family}). By Theorem~\ref{thm:A}, their groups all have
the same closure. This raises the question of which other invertible machines have this graph, and
whether the closures of their groups are the same too. We show here that, up to symmetry, only two
others have three states after minimisation, the classes \#840 and \#2402 of
Table~\ref{tab:composites}, and that the closures of their groups are smaller and contained
in $P$.

Figure~\ref{fig:debruijn}(c) shows the graph. A \emph{labelling} of the graph chooses the letters
that each edge reads and writes. It is \emph{invertible} if the two edges out of each vertex read
different letters and write different letters. For each edge, let $e$ be its label in
Figure~\ref{fig:debruijn}(c), the letter that rule 86's machine reads on it: $e = 1$ exactly on
the edges into ${\ast}1$. An invertible labelling is then determined by two functions on the
vertices, $\mu$ and $\nu$: each edge from $q$ reads $e + \mu(q)$ and writes $e + \mu(q) + \nu(q)$.
Rule 86's machine, for example, has $\mu = 0$ and $\nu = \theta$. Along a run, the vertex reached
is named by the last two values of $e$, so $\mu$ and $\nu$ are functions of a window, constant on
$\{01,11\}$. Each is therefore either affine or one of the functions $\theta$ of
\S\ref{sec:family}.
Those minimal at three states fall into ten classes of~\cite{bondarenko} (a finite check over the $64$ labellings): the
eight of \S\ref{sec:family}, when exactly one of $\mu$ and $\mu + \nu$ is affine, and \#840 and
\#2402, when neither is. The group of \#2402 is one of ten that Davis, Elder and Reeves prove to be
non-contracting~\cite{davis}.

\begin{proposition}\label{prop:other}
The groups of the labellings in classes \#840 and \#2402 are contained in $P$. So are their closures,
which therefore have infinite index in the common closure $\overline H$.
\end{proposition}
\begin{proof}
Run a labelling from the vertex $q$ on $x$, writing $y$, and let $e_i = 1$ when its $i$-th edge
enters ${\ast}1$. The vertex reached after $i$ edges is the window $e_{i-1}e_i$, so
\[
  x_i = e_i + \mu(e_{i-2},e_{i-1}), \qquad y_i = e_i + (\mu+\nu)(e_{i-2},e_{i-1}).
\]
Writing $F^\theta_q$ for the state $q$ of the machine with function $\theta$, this says the
state $q$ of the labelling is $F^{\mu+\nu}_q\,(F^{\mu}_q)^{-1}$. For \#840 and \#2402 both
functions are non-affine, so each state is in $P$ by Lemma~\ref{lem:G}, and so is the closure,
since $P$ is closed. Since $\overline H/P \cong \mathbb{Z}_2$ is infinite
(Corollary~\ref{cor:quotient}), the closure has infinite index in $\overline H$.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{figure}[bt]
\centering
\begin{tikzpicture}[every node/.style={font=\small},
                    pt/.style={circle, fill=black, inner sep=0pt, minimum size=3pt},
                    cell/.style={draw, minimum width=0.55cm, minimum height=0.45cm, inner sep=0pt},
                    gate/.style={cell, fill=black!12},
                    flip/.style={circle, fill=black, inner sep=0pt, minimum size=5pt},
                    >={Stealth[length=4pt, width=3pt]}]
  \begin{scope}
    \node[pt] (r) at (0,0) {};
    \foreach \i in {0,1} \node[pt] (a\i) at (-1.2+2.4*\i, -1.0) {};
    \foreach \i in {0,...,3} \node[pt] (b\i) at (-1.8+1.2*\i, -2.0) {};
    \foreach \i in {0,...,7} \node[pt] (c\i) at (-2.1+0.6*\i, -3.0) {};
    \foreach \i in {0,1} \draw (r) -- (a\i);
    \foreach \i in {0,...,3} {\pgfmathtruncatemacro\p{div(\i,2)} \draw (a\p) -- (b\i);}
    \foreach \i in {0,...,7} {\pgfmathtruncatemacro\p{div(\i,2)} \draw (b\p) -- (c\i);}
    \foreach \y/\l in {0/t, -1.0/f^{-1}(t), -2.0/f^{-2}(t), -3.0/f^{-3}(t)}
      \node[anchor=east] at (-2.45,\y) {$\l$};
    \foreach \y in {-1.0,-2.0,-3.0}
      \draw[->, black!60] (2.5,\y+0.12) to[bend right=40] node[right, black] {$f$} (2.5,\y+0.88);
    \node at (0,-3.45) {$\vdots$};
    \begin{scope}[shift={(-2.0,-4.6)}]
      \foreach \u in {1,...,6} {
        \ifodd\u \node[cell] (p\u) at (0.75*\u-0.75,0) {}; \else \node[gate] (p\u) at (0.75*\u-0.75,0) {}; \fi
        \node[font=\footnotesize] at (0.75*\u-0.75,-0.45) {$\u$};
      }
      \node at (4.35,0) {$\cdots$};
      \foreach \u in {1,3,5} \node[flip] at (p\u) {};
      \draw[->, thick] (p1.north) to[bend left=60] (p3.north);
      \draw[->, thick] (p3.north) to[bend left=60] (p5.north);
      \draw[->, thick] (p5.north) to[bend left=60] ++(1.5,0);
    \end{scope}
  \end{scope}
  \begin{scope}[shift={(5.4,-1.2)}]
    \node[pt] (R) at (0,0) {};
    \foreach \i in {0,1} \node[pt] (A\i) at (0.75, -0.7+1.4*\i) {};
    \foreach \i in {0,...,3} \node[pt] (B\i) at (1.5, -1.05+0.7*\i) {};
    \foreach \i in {0,...,7} \node[pt] (C\i) at (2.25, -1.225+0.35*\i) {};
    \foreach \i in {0,1} \draw (R) -- (A\i);
    \foreach \i in {0,...,3} {\pgfmathtruncatemacro\p{div(\i,2)} \draw (A\p) -- (B\i);}
    \foreach \i in {0,...,7} {\pgfmathtruncatemacro\p{div(\i,2)} \draw (B\p) -- (C\i);}
    \draw[line width=1.6pt] (R) -- (A1) -- (B2) -- (C5);
    \draw[line width=1.6pt, black!40] (R) -- (A0) -- (B1) -- (C2);
    \draw[->, black!60] ([xshift=3pt]C5.east) to[bend left=50] node[right, black] {$F$} ([xshift=3pt]C2.east);
    \node at (3.55,0) {$\cdots$};
    \begin{scope}[shift={(0,-3.4)}]
      \foreach \u in {1,...,6} {
        \ifodd\u \node[cell] (q\u) at (0.75*\u,0) {}; \else \node[gate] (q\u) at (0.75*\u,0) {}; \fi
        \node[font=\footnotesize] at (0.75*\u,-0.45) {$\u$};
      }
      \node at (5.1,0) {$\cdots$};
      \foreach \u in {1,3,5} \node[flip] at (q\u) {};
      \foreach \u in {1,2,3} \draw[densely dotted, black!45] (0.75*\u,2.0) -- (0.75*\u,0.4);
    \end{scope}
  \end{scope}
  \node at (0,-5.75) {(a)};
  \node at (7.6,-5.75) {(b)};
\end{tikzpicture}
\caption{(a)~The tree of the Basilica group, its levels the iterated preimages of a
  point $t$ under $f(z) = z^2 - 1$. (b)~The tree of a cellular automaton, level $n$
  the set of $2^n$ configurations of $n$ cells, reachable from the parent level by
  appending one cell to the lattice; a single step $F$ sends each level to itself.
  Below each tree are the letters along one path. In~(a), a generator changes
  letter~$1$ and, by a carry over the shaded letters, can change letters
  $3, 5, \dots$; in~(b), $P$ has the same pattern of shaded letters, without the carry.}
\label{fig:basilica}
\end{figure}

The results of this paper connect two long-standing objects of inquiry from very
different traditions of research. On the one hand, we have one-dimensional
cellular automata, the right-permutive among them, defined by local rules
applied synchronously to a lattice of cells. On the other, we have groups
generated by automata, acting on the rooted tree of finite words through the
states of invertible transducers, which rewrite a word one letter at a time.

The connection between these two traditions rests on a view of computation as
\emph{transduction}. Long under-appreciated in automata theory, this view
was advocated early on by Scott, who held that the functions computed by
machines are more basic than the sets they accept~\cite{scott,sutner-iterating}.
The transduction here, in which one step of the cellular automaton is read
as a Mealy automaton applied from a boundary state, is not in itself entirely
novel: it is, in fact, the de Bruijn graph, treated as a
machine~\cite{sutner-debruijn}. Yet the main findings of this paper, unlocked
by the locality of the de Bruijn graph structure, point to a deeper
significance of this view, one that has heretofore been overlooked.

That significance is algebraic, and its expression is a closure. Not a
closure of the usual kind---like that of Grigorchuk's group and its
twisted twin~\cite{bartholdi-siegenthaler}, for example---determined
by patterns on subtrees of bounded depth. Rather, the closure here,
determined at no bounded depth (Corollary~\ref{cor:fc}), is of an arithmetic kind. It is
composed of two parts, one a subgroup whose defining trait is a
recursion of leaps, the other the $2$-adic powers of a step. Between
them, the non-linearity of the rule is reduced to a single $2$-adic
count representing the progress of time.

That same concept of time, the iteration of a map, situates our
findings in the wider context of dynamical systems. The best known
of the iterated monodromy groups~\cite{nekrashevych}, the Basilica
group, acts on a tree representing time, whose levels are the
iterates of a map. In our groups, that tree becomes the row of
cells, yet the closures are closely related: the Basilica closure
has the same order as the leapfrog subgroup $P$ on every
level~\cite{pink}. Indeed, as we show elsewhere, the two arise from
a single rule~\cite{leapfrog} and share a common structure, the
Basilica closure seen over the $2$-adic integers and $P$ over
power series with coefficients in $\mathbb{F}_2$, in which addition
has no carries (Figure~\ref{fig:basilica}).

This relation extends beyond the leapfrog we have presented. Follow-up
work will show that the right-permutive cellular automata with $w$-cell
neighbourhoods, of algebraic degree $w-1$, give rise to a common leapfrog
subgroup that leaps over $w-2$ cells. The Basilica group then appears as
one of a family of iterated monodromy groups whose closures match these
subgroups in size, level by level~\cite{pink}. The width of a rule, a
span of space, thus finds its counterpart in time, as the iteration of a
map, relating the two axes of the cellular automaton within the
automorphisms of a single tree.

\section*{Use of AI}

This paper grew out of the author's earlier research on iterated systems of Mealy automata and their
connection to cellular automata~\cite{salzberg}. The author posed the questions and directed
the research at each stage. The proofs, computations and figures were produced with Claude (Anthropic;
mainly Opus~5.5). The text was written by the author in collaboration with the LLM, which was also used
for checking and editing. The author critically analysed, verified and revised the proofs, and takes
full responsibility for the contents of the paper.

\end{document}